\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs,needspace,float}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Common Centers and Extremal Spans of Irreducible Tensor Families}
\newcommand{\VersionDate}{30 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{18.5}{22}\selectfont Common Centers and Extremal Spans\\of Irreducible Tensor Families}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\allowdisplaybreaks[1]
\AddToHook{env/lemma/before}{\Needspace{6\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{8\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{6\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{7\baselineskip}}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Col}{col}
\newcommand{\ts}{^{\mathsf T}}
\newcommand{\Mat}{\mathrm M_2(K)}
\newcommand{\code}[1]{\texttt{\small #1}}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Let $S$ be a Zariski irreducible family of tensors over a field.
Suppose every flattening of every pairwise difference has rank
at most two. We ask when one translation makes all members simple.
Call a factor active if the space of directions $W=\Span(S-S)$
has support dimension at least two there. With at least five active
factors, a center exists exactly when some flattening of some
direction has rank at least three. With three or more active
factors, a center, if it exists, is unique. Three general points
recover it by linear equations on any one active singleton cut.

Over an infinite field, for $d\ge3$ factors of dimensions $n_i\ge2$,
put $T=1+\sum_i(n_i-1)$ and $N=\max_i n_i$. Among families
without a center the largest dimension of $W$ is
$\max\{T,4N,9\,\mathbf1_{d\ge4}\}$, whereas the largest dimension
of the Zariski closure is $\max\{T,2N,8\}$. We classify the extremal
affine hulls. In the four-active-factor case without a center and
with a direction of flattening rank at least three, affine dimension
at least eight forces containment in a normalized quadratic model.
An example in dimension seven shows the threshold is sharp.
\end{abstract}

\section{From differences to a common center}\label{sec:intro}

Suppose that observations have the form $x=D+t_x$, with a fixed
tensor $D$ and a simple tensor $t_x$ depending on the observation.
Taking a difference removes $D$. Every flattening of $x-y=t_x-t_y$
is then a difference of two matrices of rank at most one, so has
rank at most two. In the converse problem we
are given just these rank bounds. Can they force one value of $D$
to work for all observations and all cuts at once?

Fix a field $K$ and finite-dimensional spaces $V_i$ indexed by a
finite set $L$ of $d$ axes. Write $n_i=\dim V_i$ and
$V=\bigotimes_{i\in L}V_i$. A \emph{simple} tensor is a scalar
multiple of a product of vectors, with zero allowed.
A \emph{center} of a nonempty set $S\subseteq V$ is a tensor $D\in V$
such that $x-D$ is simple for every $x\in S$. We do not require $D\in S$.

For $I\subseteq L$, write $F_I(x)$ for the matrix with row indices on
$I$ and column indices on $I^c$, and put $r_I(x)=\rk F_I(x)$. The
two trivial cuts have rank at most one, so we can include them in
the condition
\begin{equation*}\tag{B}\label{eq:B}
  r_I(x-y)\le2\qquad(x,y\in S,\ I\subseteq L).
\end{equation*}
The space of directions of the affine hull is
\[
 W=\Span_K(S-S),\qquad h=\dim W,\qquad
 \rho=\max_{I\subseteq L,\,w\in W} r_I(w).
\]
We call $I\mid I^c$ a \emph{detecting cut} if $r_I(w)\ge3$ for
some $w\in W$. Under \eqref{eq:B} such a witness must come from
taking linear combinations. The distinction matters even for the
extremal examples in Section~\ref{sec:attain}.

Let $U_I$ be the span of all columns of $F_I(w)$ for $w\in W$,
and put $s_I=\dim U_I$. Thus $U_I$ is the space of contractions
of directions onto $I$, including their linear combinations.
We abbreviate $s_{\{i\}}$ to $s_i$. An axis is \emph{active} if
$s_i\ge2$. Let $e$ count the active axes and call the list of their
$s_i$, up to permutation, the \emph{effective dimensions}.
Irreducibility throughout the paper is for the Zariski topology on
$K$-points. We require $S$ to be nonempty and allow it to be nonclosed.

\begin{theorem}[Common centers]\label{thm:centers}
Let $S$ be irreducible and satisfy \eqref{eq:B}. Suppose $\rho\ge3$.
If $S$ has no center, its effective dimensions belong to the list
\[
    (3,3),\qquad (2,2,m)\quad(m\ge3),\qquad (2,2,2,2).
\]
In particular, if $e\ge5$ there is a unique center.
\end{theorem}

Among the families in the theorem that have no center, all three
formats occur over every infinite field, with respective maxima
$9,4m,9$ for $h$
(Sections~\ref{sec:delete}, \ref{sec:four} and~\ref{sec:attain}).
For $e\ge5$ the existence of a center conversely forces
$\rho\ge3$. One can test a linear combination of two differences
with a common base point on any fixed cut with at least two
active axes on each side
(Theorem~\ref{thm:detect}). For $e\ge3$, irreducibility
alone ensures that any center is unique. Three general points
then recover it by linear equations on any one active singleton
cut (Theorem~\ref{thm:recover}). For arbitrary sets, the condition
$\rho\ge3$ by itself still guarantees uniqueness if a center exists
(Proposition~\ref{prop:unique}).

\paragraph{Two dimensions.}
We compare $h$, the dimension of the affine hull, with
\[
    \delta(S)=\dim_{\mathrm{Krull}}\bigl(K[V]/I_K(S)\bigr),
\]
where $K[V]$ is the polynomial ring in the ambient coordinates and
$I_K(S)$ consists of the polynomials vanishing on $S$. Thus
$\delta$ measures the dimension of the Zariski closure.
For the two extremal questions take $d\ge3$ and $n_i\ge2$ and set
\[
 N=\max_i n_i,\qquad T=1+\sum_i(n_i-1),\qquad
 B_0=\max\{2N,8\},\qquad M_0=\max\{T,B_0\}.
\]

\begin{theorem}[Largest affine span]\label{thm:affine}
Let $K$ be infinite, $d\ge3$ and $n_i\ge2$ for all $i$.
Among irreducible $S$ satisfying \eqref{eq:B} without a center,
the maximum of $h$ is
\begin{equation}\label{eq:cap}
   M=\max\{T,\,4N,\,9\,\mathbf1_{d\ge4}\}.
\end{equation}
\end{theorem}

The upper bound is valid over every field. Over an infinite field
Theorem~\ref{thm:equality} describes all extremal affine hulls and
the conditions on the family inside each. The three constructions are
a Segre tangent space, the cone of matrices of rank at most one in
an $N$-by-four block, and a quadratic model on four binary factors. In the three-factor binary case the
extremal hull is the whole space. Ties between terms can give
different types of maximizers.

\begin{theorem}[Largest dimension of the closure]\label{thm:dimension}
Let $K$ be infinite, $d\ge3$ and $n_i\ge2$ for all $i$.
Among irreducible $S$ satisfying \eqref{eq:B}, the maximum of
$\delta(S)$ is $M_0$. The maximum remains $M_0$ if we exclude
families with a center.
\begin{itemize}
\item For a family without a center, equality holds exactly when
$\rho\le2$, $h=M_0$ and $\overline S$ is its affine hull.
\item For a family with center $D$, equality holds exactly when
$T=M_0$ and $\overline S=D+\Sigma$, where $\Sigma$ is the cone
of simple tensors.
\end{itemize}
\end{theorem}

For example, with four binary factors the largest affine dimension
without a center is nine. The full quadratic model attaining it
has dimension three. A full block on three binary axes attains the
largest closure dimension, eight. Table~\ref{tab:model-dim} compares
the main examples. Over finite fields an irreducible set of
points is a singleton, so the questions about attainment without
a center require infinite fields.

\paragraph{Related questions.}
For each individual difference, the tests in \eqref{eq:B} are
determinantal equations. Over $\mathbb C$, Landsberg and
Manivel~\cite[Theorem~5.1]{LM} describe the secant variety of the
Segre variety set-theoretically by the $3\times3$ minors of
flattenings. In characteristic zero the Segre case of
Raicu~\cite[Theorem~4.1 and Corollary~4.2]{Raicu} gives ideal generators when the
factor dimensions are at least two. We use the matrix rank tests
directly throughout, without imposing a bound on ordinary tensor
rank or using a secant variety description in positive characteristic.
For $d\ge4$ and $n_i\ge2$, the universal lists of cuts that suffice
to check these tests over any field were characterized
in~\cite[Theorem~1.1 and Lemma~2.1]{Tests}. We assume the outcome
for every difference and ask for one translation that works on all cuts.

A single cut leads to a classical incidence problem. For matrices
$X,Y:K^p\to K^q$, denote their graphs by $\Gamma_X,\Gamma_Y$.
Projection onto $K^p$ identifies $\Gamma_X\cap\Gamma_Y$ with
$\ker(X-Y)$. Rank--nullity gives
\begin{equation*}\tag{G}\label{eq:graph}
   \dim(\Gamma_X\cap\Gamma_Y)+\rk(X-Y)=p.
\end{equation*}
For $p,q\ge3$, the rank bound on differences thus asks that the
projectivized graphs, $k$-planes in $\mathbb P^n$ with $k=p-1$
and $n=p+q-1$, meet pairwise in dimension at least $k-2$.
Over $\mathbb C$, Morin's classification as proved by Coskun and
Riedl~\cite[Theorems~4.1 and~5.1]{CR} gives six types of maximal
irreducible families of such planes for $k=2$, $n\ge5$ and for
$k\ge3$, $n>k+2$. They treat locally closed families in the
Grassmannian and discuss containment in maximal families
\cite[Definitions~2.1 and~2.4, Remarks~2.5,~4.19 and~5.4]{CR}.
We prove the matrix alternative in Lemma~\ref{lem:matrix-family}
directly over any field before comparing different cuts. This
keeps track of the affine chart, since a matrix center must
give a graph in the chosen coordinates.

A related extremal problem over finite fields maximizes the number
of points in a family without a center~\cite[Theorem~1.3]{Block}.
There the differences have ordinary tensor rank at most two and
the nonsimple residuals from a fixed origin lie in a common
two-by-two block. Here we measure affine and closure dimensions
under the flattening bounds alone and assume irreducibility.

\paragraph{Plan of proof.}
A detecting cut gives a matrix problem. Either it has a matrix
center or both direction supports have dimension three.
In both cases Section~\ref{sec:delete} gives a deletion rule
when there is no tensor center. On either side, removing any
active axis leaves support dimension at most two on the remaining
axes of that side. This explains the short list of formats.

Two further arguments control the size and shape of the family.
On four active axes, crossing a cut converts a product of vectors
into a Kronecker product of matrices. Its minors force a polar
identity and a bound of nine on $h$. At $h\ge8$ a change of cut
gives a full support, making the polar identity rigid enough to
force one model (Theorem~\ref{thm:four-rigid}). When no cut
detects, we instead count leading words in $W$ and recover a
single Segre tangent space containing $W$ if $h>B_0$
(Theorem~\ref{thm:large-low}). The thresholds eight and $B_0$
are both sharp over infinite fields. The proof of
Theorem~\ref{thm:dimension} returns to a single detecting cut
and shows why it cannot maximize $\delta$ without a center.
We have formalized the results in Lean~4.

\section{Linear and Zariski preliminaries}\label{sec:prelim}

Choose a basis of each $V_i$ numbered from zero. An index of a tensor
is a word $a=(a_i)_{i\in L}$ with $0\le a_i<n_i$.
Write $C_I(t)=\Col F_I(t)$ for the column space of a single tensor.
Slicing a vector on $I$ onto $J\subseteq I$ means fixing the letters
on $I\setminus J$. We use the same terminology for matrices on a
smaller set of axes.

\begin{lemma}\label{lem:base}
For $x_0\in S$, one has $W=\Span_K\{x-x_0:x\in S\}$.
Translation preserves $W$ and \eqref{eq:B}, and translates the centers
by the same amount. If $W=0$, then $x_0$ is a center.
\end{lemma}
\begin{proof}
Every generator on the right is a difference, and
$x-y=(x-x_0)-(y-x_0)$. Translation cancels in every difference,
including $x-D$ if we translate $D$ as well.
When $W=0$ all points equal $x_0$.
\end{proof}

\begin{lemma}\label{lem:rank}
A matrix has rank at most $k$ if and only if all its minors of order
$k+1$ vanish. In particular this rank bound is Zariski closed for
matrices whose entries are polynomial functions.
\end{lemma}
\begin{proof}
A nonsingular square submatrix gives the corresponding lower bound
on rank. Conversely, choose $k+1$ independent columns if the rank
is larger than $k$. The resulting matrix has $k+1$ independent rows
by equality of row and column rank. Restrict to them.
\end{proof}

\begin{lemma}\label{lem:simple}
A tensor is simple if and only if its rank is at most one on each
singleton cut, equivalently on every cut. If the rank is at most one
for $J\subseteq I$ and for $I$, then it is at most one for $I\setminus J$.
\end{lemma}
\begin{proof}
For a word $a$ let $a[I:b]$ agree with $b$ on $I$ and with $a$
elsewhere. The rank-one condition allowing zero is exactly
\[
    t(a)t(b)=t(a[I:b])t(b[I:a]) \qquad\text{for all }a,b,
\]
by Lemma~\ref{lem:rank}. Exchanging $I$ and then $J$ proves the
assertion about $I\setminus J$. For $t\ne0$, take $t(a)\ne0$ and
apply the singleton exchanges successively to obtain
\[
   t(b)=t(a)\prod_{i\in L}\frac{t(a[\{i\}:b])}{t(a)} .
\]
Conversely every product, including zero, satisfies every exchange.
\end{proof}

\begin{lemma}\label{lem:irred}
Two nonempty relative principal opens in an irreducible set meet.
This property, together with nonemptiness, characterizes
irreducibility. Nonempty relative open subsets, polynomial images,
images under rational formulas defined with nonvanishing denominators,
and products of irreducible sets are irreducible. Affine space over
an infinite field is irreducible. A finite irreducible set of points
is a singleton.
\end{lemma}
\begin{proof}
The sets defined by a polynomial being nonzero form a basis of
opens. Thus the intersection property is equivalent to having no
cover by two proper closed subsets. It gives density and
irreducibility of each nonempty open subset by taking finite
intersections. In an image, pull back the two nonvanishing
conditions and clear denominators. For a product, let
$f(x,y),g(x,y)$ be nonzero at $(a,b),(c,d)$ respectively. First
choose $x$ with $f(x,b)g(x,d)\ne0$, then $y$ with $f(x,y)g(x,y)\ne0$.
This proves the assertion for the Zariski topology in all variables.

Over an infinite field the product of two nonzero polynomials is
nonzero at some point, by the univariate root bound and induction
on the number of variables. Finally, points are closed, so in any
finite set of points every subset is relatively closed.
\end{proof}

\begin{lemma}\label{lem:flat}
If $S$ is irreducible, so are $S-S$ and $F_I(S)$. For any $S$, the span of
differences of $F_I(S)$ is $F_I(W)$, and \eqref{eq:B} gives rank
at most two for each difference in $F_I(S)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:irred} to subtraction on $S\times S$ and to
flattening. The other assertions follow from linearity.
\end{proof}

\begin{lemma}\label{lem:closure}
Taking the Zariski closure in $V$ preserves irreducibility in both
directions, the truth of \eqref{eq:B}, the set of centers, and $W$.
For irreducible $S$, passing to a nonempty principal open subset of
$S$ also preserves $W$.
\end{lemma}
\begin{proof}
A polynomial vanishes on $S$ exactly when it vanishes on the closure.
This gives the assertion on irreducibility by the principal open
criterion. Apply Lemma~\ref{lem:rank} to the equations for each
fixed center and to \eqref{eq:B}, extending first one variable and
then the other. For $W$, use Lemma~\ref{lem:base} and the closed
affine subspace $x_0+W$. The same argument applies to a dense
principal open subset with a base point in that subset.
\end{proof}

\begin{lemma}\label{lem:drop}
For disjoint $I,J$ one has $s_{I\cup J}\le s_I s_J$, with
$s_{I\cup J}=s_I$ if $s_J\le1$. In particular inactive axes can be
removed from a side when computing its support dimension. Moreover
\[
   s_i\le n_i,\qquad s_\varnothing\le1,\qquad
   \dim W\le s_I s_{I^c}.
\]
\end{lemma}
\begin{proof}
The slices of $U_{I\cup J}$ onto $I$ span $U_I$, since successive
slicing of generators is the same as fixing all complementary
letters at once. The same holds for $J$. Choose $s_I$ coordinates
separating $U_I$ by taking independent rows in a basis matrix, and
similarly for $J$. On the product of the chosen coordinates,
restriction is injective on $U_{I\cup J}$. Indeed a vector vanishing
there vanishes first on the full $I$-slices at chosen $J$ coordinates,
then on every $J$-slice. If $s_J=1$, fixing a coordinate nonzero on
the supporting line recovers all the other $J$ coordinates by fixed
multipliers. This one slice therefore maps $U_{I\cup J}$ onto $U_I$.
If $s_J=0$ then $W=0$. The remaining bounds follow from the
coordinate spaces on one and zero axes and from $U_L=W$.
\end{proof}

\begin{lemma}\label{lem:fixed}
Suppose $W\ne0$, $s_i=1$, and $x_0\in S$. Restrict $S-x_0$ at a
coordinate nonzero on $U_{\{i\}}$. The restriction satisfies
\eqref{eq:B} exactly when $S$ does, and has a center exactly when
$S$ does.
\end{lemma}
\begin{proof}
Normalize a generator of $U_{\{i\}}$ to value one there.
Reinserting this fixed vector recovers every member of $S-x_0$.
Restriction takes submatrices of flattenings. Reinsertion repeats
rows or columns with scalar multipliers. Neither operation increases
the corresponding ranks. Apply these maps also to any proposed
center, and use Lemma~\ref{lem:base} to undo the translation.
\end{proof}

\section{A matrix center on one cut}\label{sec:matrix}

For a set of matrices $\mathcal X$, put
$\mathcal W=\Span_K(\mathcal X-\mathcal X)$.
A \emph{matrix center} is a matrix $H$ with $\rk(X-H)\le1$ for all
$X\in\mathcal X$. On a cut $I$, such an $H$ for $F_I(S)$ can be
reshaped to a tensor $D$ with $r_I(x-D)\le1$ for all $x\in S$.
We call $D$ a center on that cut.

\begin{lemma}\label{lem:matrix-unique}
If $\mathcal W$ contains a matrix of rank at least three,
$\mathcal X$ has at most one matrix center.
\end{lemma}
\begin{proof}
After translation suppose that $0$ and $A\ne0$ are centers.
Then $A=X-(X-A)$ has rank at most two. If $\rk A=2$, the sum
of the column spaces of $X$ and $X-A$ contains $\Col A$ and
has dimension at most two, so $\Col X\subseteq\Col A$. This
bounds the rank on $\mathcal W$ by two.

If $A=ab\ts$ has rank one, every nonzero $X$ shares its column
line or its row line with $A$. Otherwise $X-A$ would have rank
two, as seen in bases beginning with the two column and row
directions. Hence $\mathcal X$ lies in the linear space
\begin{equation}\label{eq:compression}
     \{a v\ts+u b\ts : u,v\text{ arbitrary}\}.
\end{equation}
Every element of this space has rank at most two, again a contradiction.
\end{proof}

\begin{proposition}\label{prop:unique}
Over any field, $\rho\ge3$ implies uniqueness of a center if one exists.
\end{proposition}
\begin{proof}
On a detecting cut every center gives a matrix center by
Lemma~\ref{lem:simple}. Apply Lemmas~\ref{lem:flat}
and~\ref{lem:matrix-unique} and use injectivity of flattening.
\end{proof}

The next lemma explains why one can often begin with a matrix
center even though the problem asks for a tensor center.

\begin{lemma}\label{lem:matrix-family}
Suppose $\mathcal X$ is irreducible, all pairwise differences have
rank at most two, and some element of $\mathcal W$ has rank at
least three. Then $\mathcal X$ has a matrix center or the columns
of $\mathcal W$ span a space of dimension three and so do its rows.
\end{lemma}
\begin{proof}
Both dimensions are at least three. If one is at least four,
transpose if necessary to put that one on the column side.
Translate by a member of $\mathcal X$. The resulting family contains
zero, has ranks at most two and has the same column and row spans as
$\mathcal W$. If the rank never reaches two, zero is a center.

We will twice use the following observation. In an irreducible
matrix family of ranks at most two, reaching two and with pairwise
differences of rank at most two, suppose the columns of the members
span dimension at least four and the rows span dimension at least
three. Then a fixed nonzero column $a$ can be adjoined to every
member without raising the rank above two.

Indeed, fix a rank-two member $X$. For any member $Y$,
\[
  \rk[\,X\ \ Y\,]\le3
  \qquad\text{or}\qquad
  \rk\begin{bmatrix}X\\Y\end{bmatrix}\le2 .
\]
If the column spaces meet nontrivially the first inequality holds.
Otherwise $\ker(X-Y)=\ker X\cap\ker Y$, giving the second.
Both conditions are closed in $Y$. The second cannot hold for all
$Y$, since every row would lie in the row plane of $X$. The first
therefore holds for all $Y$.

Thus the column planes of the rank-two members meet pairwise.
They span dimension at least four, since the rank-two locus is dense
and containment of columns in a fixed subspace is closed.
Two distinct planes meet in a line and span a three-space.
Any plane outside this three-space must contain that line in order
to meet both. Any plane inside must also contain the line to meet
one outside. Choose $a\ne0$ on the line. By density,
$\rk[\,X\ \ a\,]\le2$ on the whole family. This proves the observation.

Apply the observation to the translated family. To find a common
row for the augmented matrices, apply the same observation to
their transposes $[\,X\ \ a\,]\ts$.
The latter family is irreducible, attains rank two and still has
differences of rank at most two. Its row span has dimension at
least four. Its column span projects onto the old row span and
contains the last coordinate line by taking $X=0$. Thus it too has
dimension at least four. The second application gives a nonzero
$(b\ts,t)$ such that
\[
       \rk\begin{bmatrix}X&a\\ b\ts&t\end{bmatrix}\le2
       \qquad\text{for every }X.
\]
For $t\ne0$, clearing the last column gives the center $ab\ts/t$.
For $t=0$, use a row with $a_i\ne0$ as pivot. All the other rows
after elimination are multiples of $(b\ts,0)$, since $b\ne0$.
With $v\ts$ the original $i$th row of $X$ divided by $a_i$, this
puts $X$ in \eqref{eq:compression}, contradicting the rank
hypothesis on $\mathcal W$. Translating back proves the result.
\end{proof}

\section{Deleting an active axis}\label{sec:delete}

For the rest of this section assume that $S$ is irreducible,
satisfies \eqref{eq:B}, and has a detecting cut $A\mid B$. In
particular $s_A,s_B\ge3$. We shall use the condition
\begin{equation}\label{eq:delete}
        s_{A\setminus\{i\}}\le2
        \qquad\text{for every active }i\in A,
\end{equation}
and its counterpart on $B$. We first derive the consequences of
\eqref{eq:delete}. We then prove it when $S$ has no tensor center,
distinguishing whether the detecting cut has a matrix center.

\subsection{Three leading words}
Order the axes once and for all, and use lexicographic order on
words. The \emph{lead} of a nonzero array is the first word at
which its entry is nonzero.

\begin{lemma}\label{lem:leads}
For a space $U$ of arrays, let $E$ be the set of leads of its
nonzero elements. Then $\dim U=|E|$.
\end{lemma}
\begin{proof}
Restriction to $E$ is injective, since a nonzero vector in the
kernel would be nonzero at its own lead. Conversely choose a
vector for each lead. In any nontrivial linear relation evaluate
at the first lead with nonzero coefficient to get a contradiction.
\end{proof}

\begin{lemma}\label{lem:side}
Under \eqref{eq:delete}, $A$ has one active axis of support
dimension $s_A\ge3$, or two active axes of support dimension two each.
\end{lemma}
\begin{proof}
Choose three elements of $U_A$ with distinct leads by
Lemma~\ref{lem:leads}. If the leads remain distinct on $J\subseteq A$,
then $s_J\ge3$. Indeed, slice each vector by fixing the complementary
letters to those of its own lead. The resulting vectors lie in $U_J$
and have the three projected leads. Distinct leads give independence
by looking at the first one in any proposed relation.

At most two coordinates suffice to separate three words. First
separate two of them. The third then needs to be distinguished from
at most one of the first two. By \eqref{eq:delete}, every active
axis must occur among these coordinates. Removing inactive axes
preserves $s_A$ by Lemma~\ref{lem:drop}, so at least one axis is
active. In the case of two, deleting one leaves the other with
support dimension at most two and hence exactly two.
\end{proof}

\subsection{A cut without a center}

\begin{lemma}\label{lem:avoid}
For any prescribed nonzero column vector $a$ there is a difference
$z\in S-S$ with $r_A(z)=2$ and $a\notin C_A(z)$. Two prescribed
nonzero vectors may be avoided simultaneously.
\end{lemma}
\begin{proof}
Suppose every column plane of a rank-two difference contains $a$.
Project columns modulo $Ka$. Then all projected differences have
rank at most one. This also holds on their span. To see this,
translate the projected family to contain zero. Every nonzero
member has rank one and any two share their column or their row
line, by the rank-one argument in Lemma~\ref{lem:matrix-unique}.
If two column lines differ, the corresponding row lines agree and
every other member must share that row line, since it cannot share
both column lines. Otherwise there is already a common column line.
The rank bound follows in either case, including the zero family.

Lifting back adds at most one to the rank on the whole span,
contrary to detection. Finally the desired avoidance condition is
$\rk[\,F_A(z)\ \ a\,]\ge3$ under \eqref{eq:B}. This is open, so
two such conditions can be met together on the irreducible set
$S-S$ by Lemma~\ref{lem:flat}.
\end{proof}

\begin{lemma}\label{lem:delete}
If $A\mid B$ has no matrix center then \eqref{eq:delete} holds.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:matrix-family}, $s_A=s_B=3$. Suppose $i\in A$
is active and $s_J\ge3$ for $J=A\setminus\{i\}$. Consider the
planes $H=C_A(z)$ for $z\in S-S$ of $A$-rank two. For any such
plane let $H_J$ denote the span of its slices onto $J$. Thus
$H_J=C_J(z)$ has dimension at most two by \eqref{eq:B}.

Two distinct planes $H,H'$ span $U_A$ and meet in a line.
Consequently $H_J+H'_J=U_J$ has dimension at least three.
For $0\ne w\in H\cap H'$, all its slices onto $J$ belong to
$H_J\cap H'_J$. This intersection is therefore nonzero. Both
$H_J,H'_J$ must have dimension two and their intersection dimension
one. Viewed on $J\mid\{i\}$, the vector $w$ has rank one.

Fix $H$. By Lemma~\ref{lem:avoid} we can choose a second plane
avoiding any two specified nonzero vectors of $H$. Hence $H$
contains at least three distinct lines of rank-one vectors on
$J\mid\{i\}$. Start with an intersection line, avoid it to obtain
a second, then avoid both to obtain a third. Scale generators
of two lines so that their sum generates a third. Since this sum
has rank one, the two generators share a column line or a row line.
A common $J$ line is impossible since $\dim H_J=2$. Thus all of
$H$ has a common $i$ line. Any two distinct planes share a nonzero
vector, so their $i$ lines agree. Two such planes exist by
Lemma~\ref{lem:avoid} and span $U_A$, forcing $s_i=1$.
\end{proof}

\begin{proposition}\label{prop:no-cut}
If the detecting cut has no matrix center, each side has effective
dimensions $(3)$ or $(2,2)$, and $\dim W\le9$.
\end{proposition}
\begin{proof}
Use Lemmas~\ref{lem:delete} and~\ref{lem:side} on both sides.
Now $s_A=s_B=3$, so Lemma~\ref{lem:drop} gives the dimension bound.
\end{proof}

\subsection{A cut with a center}
Let $D$ be a center on $A\mid B$. Write $X=x-D$ and $Y=y-D$
for residuals with $x,y\in S$. We say a block $T$ \emph{splits}
if $r_T(X)\le1$ for every residual. In particular $A$ and $B$ split.

First consider any two tensors $X,Y$ and disjoint blocks $J,T$.
If $C_T(X)\cap C_T(Y)=0$, then
\begin{equation}\label{eq:separate}
       C_J(X-Y)=C_J(X)+C_J(Y).
\end{equation}
Indeed the column spaces on $J^c$ also meet only in zero, since all
$T$-slices of a vector in their intersection vanish. Thus
$\ker F_{J^c}(X-Y)=\ker F_{J^c}(X)\cap\ker F_{J^c}(Y)$.
The difference and the vertical stack of the two matrices have
the same kernel, hence the same rank. Their row spaces coincide
by inclusion, giving \eqref{eq:separate} after transposition.

\begin{lemma}\label{lem:split-support}
Suppose $T$ splits, $s_T\ge2$ and $J\cap T=\varnothing$.
Then $C_J(X)\subseteq U_J$ for every residual $X$. This inclusion
uses neither irreducibility nor \eqref{eq:B}. Under both assumptions,
if one residual has $r_J(X)\ge2$, then $s_J\le2$.
\end{lemma}
\begin{proof}
Fix a nonzero residual $X$. The points $y\in S$ for which
$C_T(X)$ and $C_T(Y)$ are independent lines form a nonempty open
subset. Indeed the concatenated matrix must have rank at least
two. If it never did, the $T$-support of every difference would
lie in the line $C_T(X)$.

For the first assertion choose such a $y$ and use \eqref{eq:separate} with
$X-Y=x-y\in W$. For $X=0$ the inclusion is immediate.

For the second assertion, assume $r_J(X)\ge2$. Then \eqref{eq:separate} and \eqref{eq:B} bound the dimension
of the sum by two on the nonempty open set just found. This bound
on a concatenated matrix is closed, so irreducibility extends it to
every $y\in S$. All $C_J(Y)$ therefore lie in the same
two-dimensional space $C_J(X)$, which then contains $U_J$.
\end{proof}

\begin{lemma}\label{lem:blocks}
If disjoint blocks $T,U$ split and $s_T,s_U\ge2$, then every
singleton outside $T\cup U$ splits.
\end{lemma}
\begin{proof}
Suppose $i$ is outside both and $r_{\{i\}}(X)\ge2$. Choose $Y$
whose lines on $T$ and on $U$ are both independent of those of
$X$, using irreducibility. Across $T\cup\{i\}$ the rank of $X$
is at least two by Lemma~\ref{lem:simple} applied to nested cuts.
The rank of $Y$ is at least one. The column spaces meet only in
zero, since their slices onto $T$ lie on independent lines.
Likewise the row spaces meet only in zero by slicing onto $U$.
The rank of the difference is then the sum of the ranks. Indeed
disjoint column spaces give the intersection of the kernels as in
Lemma~\ref{lem:matrix-family}, and the stacked rows span the direct
sum of the row spaces. This contradicts \eqref{eq:B}.
\end{proof}

\begin{lemma}\label{lem:cdel}
If $D$ is not a tensor center, \eqref{eq:delete} holds.
\end{lemma}
\begin{proof}
Let $i\in A$ be active and set $J=A\setminus\{i\}$. Assume
$s_J\ge2$. If $\{i\}$ splits, then so does $J$ by
Lemma~\ref{lem:simple}. In that case $\{i\},J,B$ are three
disjoint split blocks of support dimension at least two.
For any axis apply Lemma~\ref{lem:blocks} to the two blocks
that do not contain it. All singleton cuts split, which would make $D$ a tensor
center. Hence some residual $X$ has $r_{\{i\}}(X)\ge2$. Since $A$
splits, $r_J(X)\ge2$ as well by Lemma~\ref{lem:simple}.
The second part of Lemma~\ref{lem:split-support} with $T=B$ gives
$s_J\le2$.
\end{proof}

\begin{lemma}\label{lem:single}
If each side has just one active axis, $D$ is a tensor center.
\end{lemma}
\begin{proof}
For every $J\subseteq A$, use $T=B$ in Lemma~\ref{lem:split-support} to
obtain $C_J(X)\subseteq U_J$. This gives rank at most one on
every inactive singleton of $A$ and on their union by
Lemma~\ref{lem:drop}. Since $A$ splits, the remaining singleton
splits by Lemma~\ref{lem:simple}. Repeat on $B$.
\end{proof}

\begin{proposition}\label{prop:with-cut}
If $D$ fails to be a tensor center then the effective dimensions
are $(2,2,m)$ with $m\ge3$ or $(2,2,2,2)$. In the former case
$\dim W\le4m$.
\end{proposition}
\begin{proof}
Apply Lemmas~\ref{lem:cdel} and~\ref{lem:side} on both sides and
exclude two single active axes by Lemma~\ref{lem:single}.
A side with two active axes has support dimension at most four
by Lemma~\ref{lem:drop}. This proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:centers}]
Choose any detecting cut. If $S$ has no center, the two cases in
Propositions~\ref{prop:no-cut} and~\ref{prop:with-cut} exhaust the
possibilities. Each allows at most four active axes. Thus $e\ge5$
forces existence. Proposition~\ref{prop:unique} gives uniqueness.
\end{proof}

\section{Detection and recovery from three points}\label{sec:detect}

Once a center exists, the active axes constrain the ranks in $W$.
We first use these ranks to test existence. We then recover a center
by linear equations even when no cut detects a rank of three.

\subsection{A test by differences}

A statement for a general triple means that it holds on a nonempty
relatively open subset of $S^3$. For irreducible $S$ this subset is
dense by Lemma~\ref{lem:irred}. For a block $I$ consider the condition
\begin{equation}\label{eq:side-test}
 I\text{ contains at least two active axes}\quad\text{or}\quad s_I\ge3.
\end{equation}

\begin{lemma}\label{lem:triple}
Let $S$ be irreducible with center $D$. For a general triple
$x_1,x_2,x_3$ put $X_j=x_j-D$. On every active axis $i$ the three
lines $C_{\{i\}}(X_j)$ are pairwise distinct. On every block $I$
satisfying \eqref{eq:side-test}, the three lines $C_I(X_j)$ are
linearly independent.
\end{lemma}
\begin{proof}
For each active $i$ and each pair of indices require the two
singleton flattenings, placed side by side, to have rank at least
two. This is an open condition by Lemma~\ref{lem:rank}. It is nonempty
because otherwise all residual columns would lie in a fixed space
of dimension at most one. That space would contain $U_{\{i\}}$.
Similarly, when $s_I\ge3$ we can require the three flattenings on
$I$, placed side by side, to have rank at least three. Indeed the
span of all the residual columns contains $U_I$, and each residual
has rank at most one. The finitely many open conditions can be met
simultaneously.

Suppose $I$ contains two active axes $i,k$. Each $C_I(X_j)$ is
generated by the product of the corresponding factors of $X_j$.
A functional on the $i$-factor can annihilate the second product
without killing the first. A functional on the $k$-factor can do the
same for the third. Contracting by both isolates the first product
in any linear relation. Permuting the indices proves independence.
\end{proof}

\begin{theorem}\label{thm:detect}
Let $S$ be irreducible and satisfy \eqref{eq:B}, with $e\ge5$.
Fix a cut $A\mid B$ whose two sides satisfy \eqref{eq:side-test}
and a scalar $\lambda\in K\setminus\{0,1\}$. The following are equivalent.
\begin{enumerate}
\item $S$ has a center.
\item $\rho\ge3$.
\item There are $x_1,x_2,x_3\in S$ with
\begin{equation}\label{eq:detect}
 r_A\bigl((x_1-x_2)-\lambda(x_3-x_2)\bigr)\ge3.
\end{equation}
\end{enumerate}
When they hold, the rank in \eqref{eq:detect} is exactly three
for every successful triple, and any such triple recovers the
unique center. A general triple succeeds simultaneously for all
the indicated cuts.
\end{theorem}
\begin{proof}
Such a cut exists by putting two active axes on one side and
leaving the rest on the other. Also $K$ is infinite, since an
irreducible set of points over a finite field is a singleton.
If $D$ is a center, write $F_A(x_j-D)=u_jv_j\ts$ for the general
triple of Lemma~\ref{lem:triple}. Both lists $(u_j)$ and $(v_j)$ are
independent. The observed matrix in \eqref{eq:detect} is therefore
\[
 [u_1\ u_2\ u_3]\operatorname{diag}(1,\lambda-1,-\lambda)
 [v_1\ v_2\ v_3]\ts
\]
of rank three. This implication uses only the existence of the
center, irreducibility and the two side conditions.
Conversely, the tensor in \eqref{eq:detect} belongs to $W$. Thus a
successful triple gives $\rho\ge3$, and Theorem~\ref{thm:centers}
gives existence and uniqueness.

For any successful triple the same matrix factorization forces
both lists to be independent, since each has length three. Set
$M_{ij}=F_A(x_i-x_j)$. Its column space is $Ku_i+Ku_j$ for $i\ne j$,
by independence of $v_i,v_j$. Hence for distinct $i,j,k$,
\[
 L_i=\Col M_{ij}\cap\Col M_{ik}=Ku_i.
\]
Let $\pi_1$ project $L_1\oplus L_2$ onto $L_1$ along $L_2$. Applying
it to each column of $M_{12}$ gives $u_1v_1\ts$. We recover $D$ by
\[
                   F_A(D)=F_A(x_1)-\pi_1 M_{12}.
\]
A single unsuccessful triple does not rule out a center.
For instance, on the cone of simple tensors in five binary
factors over an infinite field, take $u,0,\lambda u$ with
$u$ the all-ones tensor. The three points are distinct, but
the test gives a multiple of $u$.
\end{proof}

\begin{corollary}\label{cor:centered-low}
If $S$ is irreducible with a center and $\rho\le2$, then $e\le3$.
When $e=3$ all active supports have dimension two, and when $e=2$
at least one does. In particular $h\le\max\{2N,8\}$, taking $N=0$ if there are no axes.
\end{corollary}
\begin{proof}
By the first part of the proof of Theorem~\ref{thm:detect}, no cut
can satisfy \eqref{eq:side-test} on both sides. Four active axes
would give such a cut. If $s_i\ge3$, the complement of $i$ therefore
has at most one active axis and support dimension at most two.
Lemma~\ref{lem:drop} allows the inactive axes to be dropped in this
last count. The product of the active dimensions bounds $h$ by the
same lemma, giving the assertion.
\end{proof}

\subsection{A linear system on singleton cuts}

For a quadratic minor $q$ write
$B_q(X,Y)=q(X+Y)-q(X)-q(Y)$. For rows $i,j$ and columns $b,c$
this is
\[
 X_{ib}Y_{jc}+Y_{ib}X_{jc}-X_{ic}Y_{jb}-Y_{ic}X_{jb},
\]
bilinear in every characteristic.

\begin{lemma}\label{lem:polar}
Let $M,Y$ have the same size and $\rk M\ge2$. If $B_q(M,Y)=0$
for every two-row, two-column minor $q$, then
$\Col Y\subseteq\Col M$ and $\Col Y\ts\subseteq\Col M\ts$.
\end{lemma}
\begin{proof}
Write $[Y_b]$ for the class of column $b$ modulo $\Col M$.
Expanding the polar equations for columns $b,c$ and one fixed
row $i$, with the other row varying, gives
\[
                  M_{ic}[Y_b]=M_{ib}[Y_c].
\]
Two rows and two columns with nonzero minor first give
$[Y_b]=[Y_c]=0$ for those columns. Pairing one of them with
any other column makes all classes zero. Transposition proves
the second inclusion.
\end{proof}

\begin{theorem}\label{thm:recover}
Suppose $S$ is irreducible and $e\ge3$. Fix $x_0\in S$ and let $q$
run over all quadratic minors of all singleton flattenings,
viewed as functions on $V$. Then $S$ has at most one center.
A center exists if and only if the linear system
\begin{equation}\label{eq:center-system}
 B_q(x-x_0,D)=q(x)-q(x_0) \qquad (x\in S,\ \text{all }q)
\end{equation}
has a unique solution $D$ and $x_0-D$ is simple.
When a center exists, a general triple recovers it by
\eqref{eq:center-system} restricted to those three points with one as base,
using any one active singleton cut.
\end{theorem}
\begin{proof}
Equation~\eqref{eq:center-system} says $q(x-D)=q(x_0-D)$. Thus every
center solves the system, and a solution passing the test at
$x_0$ is a center by Lemma~\ref{lem:simple}.

Suppose a center exists. Choose the triple of Lemma~\ref{lem:triple}
and an active axis $i$. In the singleton flattening at $i$ the
residuals have pairwise distinct column lines, and their row lines
$R_1,R_2,R_3$ are independent because the complement contains
two active axes. Each pairwise difference has rank two and row
space $R_j+R_k$ for the corresponding indices $j,k$.
A vector $Z$ in the homogeneous kernel for the triple satisfies
the polar equations with all three differences, by subtraction.
Lemma~\ref{lem:polar} puts every row of $F_{\{i\}}(Z)$ in
\[
        (R_1+R_2)\cap(R_1+R_3)\cap(R_2+R_3)=0.
\]
Hence $Z=0$. For any original base $x_0$, subtracting two
equations of the full system gives the corresponding equation
on the triple. This proves uniqueness in both systems.
\end{proof}

Theorem~\ref{thm:recover} imposes no rank hypothesis on the
differences or their span. Solving the equations on a sample alone
cannot certify the condition on every $x\in S$. For example, take
the full binary three-factor space over an infinite field and
sample a general triple on its simple cone. The triple uniquely
recovers zero and passes the base point test, but the whole space
has no center, as we verify in Section~\ref{sec:equality}.

\begin{example}\label{prop:two-axes}
The threshold of three active axes is sharp. Over an infinite
field take all
\[
 X(t)=\begin{pmatrix}1&t\\ t^{-1}&1\end{pmatrix}
 \qquad(t\in K^\times).
\]
This is an irreducible image of $K^\times$. For $t\ne1$ the
difference $X(t)-X(1)$ is invertible, so both axes are active.
Yet each $\operatorname{diag}(1-r,1-r^{-1})$ with $r\in K^\times$
is a center, as the residual has determinant zero.
\end{example}

\section{Four active axes of support dimension two}\label{sec:four}

Bounding each support by four in Lemma~\ref{lem:drop} would allow
sixteen directions here. To obtain nine, we use a cut that crosses the
original one. Assume the hypotheses of Section~\ref{sec:delete},
with a center $D$ on $A\mid B$ which fails to be a tensor center,
and two active axes of support dimension two on each side.

\subsection{Selecting four coordinates on each side}

Choose an active $i\in A$ and $k\in B$. Put $J=A\setminus\{i\}$
and $H=B\setminus\{k\}$. All four blocks $\{i\},J,\{k\},H$
have support dimension two by Lemma~\ref{lem:drop}. In each block
choose two coordinate evaluations separating its support.

\begin{lemma}\label{lem:grid}
Reading the four chosen pairs on $\{i\},J$ gives an injective map
$G_A:U_A\to\Mat$, preserving rank across $\{i\}\mid J$.
The same holds for $G_B:U_B\to\Mat$ on $\{k\},H$.
\end{lemma}
\begin{proof}
On $U_A$ the columns of the internal matrix belong to $U_{\{i\}}$.
Restriction to the two rows chosen on this block is injective on
the column space and preserves its dimension. The rows belong
to $U_J$, so the same argument restricted to the chosen columns
preserves row rank. A zero reading therefore means a zero vector.
The other side works identically.
\end{proof}

\begin{lemma}\label{lem:patch}
There are a fixed column $b$ and a fixed row $a$ of the residual
matrices $F_A(X)$ such that on a nonempty principal open subset
$S^\circ\subseteq S$ the matrices
\[
  P_x=G_A(F_A(X)_{\cdot b}),\qquad
  T_x=G_B((F_A(X)_{a\cdot})\ts)
\]
are both invertible. There $p_x=F_A(X)_{ab}\ne0$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:split-support} with $T=B$
to place the columns in $U_A$, and with $T=A$ to place the
transposed rows in $U_B$. We do not need $X$ itself to lie in $W$. In the proof of Lemma~\ref{lem:cdel},
$s_J=2$ gave some residual of rank at least two on $\{i\}$.
Its nonzero columns on $A\mid B$ are proportional, so any one
of them has that same internal rank on $\{i\}\mid J$.
Choose such a column $b$. Lemma~\ref{lem:grid} gives
$\det P_x\ne0$ there. Choose $a$ likewise on the other side.
The nonvanishing loci of the two determinants meet by
irreducibility. On their intersection, the chosen column and row
of the rank-one matrix are nonzero, so their intersection entry
is nonzero too.
\end{proof}

Write $Q_x=p_x^{-1}T_x$. For matrices we use $\otimes$ for the
Kronecker product. Figure~\ref{fig:cross} shows how the change of
cut acts on the selected entries.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \s in {0,6.9}{
  \begin{scope}[xshift=\s cm]
    \foreach \x/\y/\t in {0/1/i,1.65/1/J,0/0/k,1.65/0/H}{
      \node[draw,minimum width=1.14cm,minimum height=.61cm,rounded corners=2pt]
        at (\x,\y) {$\t$};
    }
  \end{scope}
}
\draw[thick,ink] (-.91,.5)--(2.56,.5);
\draw[thick,ink] (7.725,-.64)--(7.725,1.64);
\node[left] at (-.66,1) {rows};
\node[left] at (-.66,0) {columns};
\node[above] at (6.9,1.3) {rows};
\node[above] at (8.55,1.3) {columns};
\draw[->,thick] (2.96,.5)--node[above]{regroup} (5.63,.5);
\node at (.825,-1.02) {$\operatorname{vec}(P_x)\operatorname{vec}(Q_x)\ts$};
\node at (7.725,-1.02) {$P_x\otimes Q_x$};
\end{tikzpicture}
\caption{Two arrangements of the same sixteen entries of a residual
on $S^\circ$. Each block has two selected indices. The solid line
separates row and column blocks. On the left each matrix is read as
a vector in lexicographic order. On the right the row indices come
from $i$ and $k$.}\label{fig:cross}
\end{figure}

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:cross}
Read the sixteen entries of a tensor on the chosen coordinates
as a matrix with rows on $\{i,k\}$ and columns on $J\cup H$.
This linear map is injective on $W$ and takes $X=x-D$, for
$x\in S^\circ$, to $P_x\otimes Q_x$. In particular
\begin{equation}\label{eq:cross}
 \rk(P_x\otimes Q_x-P_y\otimes Q_y)\le2\qquad(x,y\in S^\circ).
\end{equation}
\end{lemma}
\begin{proof}
Before regrouping, the chosen rows and columns separate the two
supports by Lemma~\ref{lem:grid}. As in Lemma~\ref{lem:drop},
they determine every member of $W$. Now the rank-one matrix
$F_A(X)$ is the product of its $b$th column and $a$th row divided
by $p_x$. Thus a selected entry with indices $(u,v,w,z)$ on the
four blocks is $(P_x)_{uv}(Q_x)_{wz}$. Putting $(u,w)$ on the row
side and $(v,z)$ on the column side gives the claimed Kronecker
product. The difference is a submatrix of $F_{\{i,k\}}(x-y)$.
\end{proof}

\subsection{What a crossed cut forces}

For $P,R\in\Mat$ put
\[
    \beta(P,R)=\det(P+R)-\det P-\det R
             =\tr((\adj P)R).
\]
The last identity follows by expanding the two-by-two determinants.

\begin{lemma}\label{lem:det-relation}
For invertible $P,Q,R,T\in\Mat$ consider the two equalities
\begin{align}
      \det P\det Q &= \det R\det T,\label{eq:product}\\
      \beta(P,R)&=(\det P\det Q)\,\beta(Q^{-1},T^{-1}).\label{eq:polar}
\end{align}
Together they imply $\rk(P\otimes Q-R\otimes T)\le2$.
Conversely this rank bound gives both equalities if $P,R$ are
nonproportional and $Q,T$ are nonproportional. For arbitrary
invertible factors the rank bound and \eqref{eq:product} imply
\eqref{eq:polar}.
\end{lemma}
\begin{proof}
Set $E=P^{-1}R$, $F=QT^{-1}$. Multiply the difference on the
left by $P^{-1}\otimes I_2$ and on the right by $I_2\otimes T^{-1}$,
giving $M=I_2\otimes F-E\otimes I_2$ of the same rank.
Equalities \eqref{eq:product} and \eqref{eq:polar} say respectively
that $u=0$ and $v=0$, where
\[
     u=\det E-\det F,\qquad v=\tr F-\tr E.
\]
Indeed $\beta(P,R)=\det P\tr E$ and
$\beta(Q^{-1},T^{-1})=\tr F/\det Q$.

Put $C=uI_2+v\adj F$. The matrix of signed minors of order three,
transposed, is
\begin{equation}\label{eq:adj}
    \adj M=I_2\otimes(FC)-(\adj E)\otimes C.
\end{equation}
For clarity, write $E=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
Expanding cofactors of
$\left(\begin{smallmatrix}F-aI_2&-bI_2\\-cI_2&F-dI_2\end{smallmatrix}\right)$
in two-by-two blocks gives
\[
 \begin{bmatrix}
 (F-dI_2)C & bC\\
 cC & (F-aI_2)C
 \end{bmatrix},\qquad
 C=\begin{bmatrix}u+vF_{22}&-vF_{12}\\-vF_{21}&u+vF_{11}\end{bmatrix}
\]
with entries of $F$ numbered from one. Thus \eqref{eq:adj} involves
no division, even in characteristic two.

The rank bound is equivalent to vanishing of \eqref{eq:adj}.
This holds if $u=v=0$. Conversely suppose the adjugate vanishes.
If $C\ne0$, comparison at one nonzero entry of $C$ in all four
blocks gives $\adj E=tI_2$ and $FC=tC$, hence $E=tI_2$.
Under the nonproportionality hypotheses neither $E$ nor $F$ is
scalar, so $C=0$. Since $\adj F$ is nonscalar, $u=v=0$ follows.
Finally, if $u=0$ is known and $v\ne0$, then $C=v\adj F$ is
invertible. We obtain $F=tI_2=E$, contradicting $v\ne0$.
\end{proof}

\begin{lemma}\label{lem:reduce}
There is one $c\in K^\times$ such that on $S^\circ$
\[
    \det P_x\det Q_x=c,\qquad
    \beta(P_x,P_y)=c\,\beta(Q_x^{-1},Q_y^{-1})\quad(x,y\in S^\circ).
\]
\end{lemma}
\begin{proof}
Fix $x,y$. The open subset $S^\circ$ has the same direction space
by Lemma~\ref{lem:closure}. Thus both supports still have dimension
at least three. Choose $z\in S^\circ$ whose residual line on each
side is independent of the corresponding line for $x$ and also
of the one for $y$. Each of these four conditions is a nonempty
open condition by the argument of Lemma~\ref{lem:split-support}.
The sampled matrices retain this nonproportionality by
Lemma~\ref{lem:grid}, including after normalization by the pivot.
Apply Lemma~\ref{lem:det-relation} and \eqref{eq:cross} first to
$x,z$ and then to $y,z$. The determinant products at $x$ and $y$
are both equal to the one at $z$. Their common value is nonzero.
The last assertion of that lemma now gives the polar identity
for $x,y$ themselves.
\end{proof}

\subsection{A quadratic map in four variables}

\begin{lemma}\label{lem:quadratic}
Let $(P_x,Q_x)$ be any family in $\Mat\times\Mat$ with $Q_x$
invertible and
$\beta(P_x,P_y)=c\,\beta(Q_x^{-1},Q_y^{-1})$ for all pairs, with
fixed $c\ne0$. The span of differences of $P_x\otimes Q_x$ has
dimension at most nine.
\end{lemma}
\begin{proof}
Write $Z_x=Q_x^{-1}$. In the eight-dimensional space of matrix
pairs the bilinear form
\[
    ((P,Z),(R,U))\longmapsto\beta(P,R)-c\,\beta(Z,U)
\]
is nondegenerate. Indeed pairing with the four matrix units in
each component retrieves each entry up to sign and a nonzero
factor. The span of $(P_x,Z_x)$ is totally isotropic for this
form. It lies in its orthogonal complement and hence has dimension
at most four.

On this subspace consider the homogeneous quadratic map
\[
           (P,Z)\longmapsto(P\otimes\adj Z,\det Z).
\]
The adjugate is linear in size two. In at most four coordinates
there are at most ten quadratic monomials, four squares and six
mixed products. Hence the values of the map span dimension at
most ten, even in characteristic two. Multiplying the value at
$(P_x,Z_x)$ by $\det Q_x$ gives $(P_x\otimes Q_x,1)$.
Differences of these normalized vectors have last coordinate
zero, losing at least one dimension for a nonempty family.
The empty family has zero difference span.
\end{proof}

\begin{proposition}\label{prop:nine}
In the four-axis case of Proposition~\ref{prop:with-cut},
$\dim W\le9$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:closure}, the differences on $S^\circ$ span
$W$. By Lemma~\ref{lem:cross}, the crossed matrix map preserves
this dimension. Apply Lemmas~\ref{lem:reduce} and~\ref{lem:quadratic}.
\end{proof}

\section{Spaces of low flattening rank}\label{sec:low}

Here $W$ can be any linear space of tensors. We assume $d\ge3$
and $n_i\ge2$ throughout the section. Write $h=\dim W$ and recall
\[
  T=1+\sum_i(n_i-1),\qquad B_0=\max\{2N,8\},\qquad M_0=\max\{T,B_0\}.
\]
We first determine the maximum of $h$ when $\rho\le2$, so the rank
bound holds on all of $W$. We then use the leads and the matrix argument to find
a single tangent space containing $W$ when $h>B_0$ and
$K$ is infinite.

\begin{proposition}\label{prop:low}
Over any field, the largest dimension of a linear space $W$ with
$\rho\le2$ is $M_0$.
\end{proposition}

\subsection{Counting leading words}

Let $E$ be the set of leads of nonzero elements of $W$ in the fixed
lexicographic order. On a cut, a \emph{matching} is a set of words
with pairwise distinct row projections and pairwise distinct column
projections. As in Meshulam~\cite[Theorem~1]{Meshulam}, we use
leading positions to bound rank. The same order must work even when
row axes and column axes alternate.

\begin{lemma}\label{lem:matching}
Fix a cut $I$. If $r_I(w)\le2$ for every $w\in W$, then $E$ has no
matching of size three on this cut.
\end{lemma}
\begin{proof}
Suppose the leads $x_1,x_2,x_3$ of $u_1,u_2,u_3$ form a matching.
Let $D(u)$ be the minor on those three rows and columns, with the
leads on the diagonal. By hypothesis
\[
 D(u_1+u_2+u_3)-\sum_{a<b}D(u_a+u_b)+\sum_a D(u_a)=0.
\]
Expanding leaves precisely the signed products using each vector
once. In each product the three indices of the entries sum
coordinatewise to $x_1+x_2+x_3$, since we use each chosen row
and column once. We add letters in the nonnegative integers.
A nonzero entry from $u_a$ has index lexicographically at least
$x_a$. Additivity of this order forces equality in all three
positions. Only the diagonal product $\prod_a u_a(x_a)$ survives.
It is nonzero, a contradiction.
\end{proof}

\begin{lemma}\label{lem:compress}
A word set admitting no matching of size three on any cut can be
replaced by a coordinatewise downward closed set of the same
cardinality with the same prohibition.
\end{lemma}
\begin{proof}
Fix an axis $i$ and two letters $\ell<b$ on it. Replace $b$ by
$\ell$ wherever the resulting word was absent. This preserves
cardinality. Suppose a matching of size three occurs after the
move. Orient the cut with $i$ on the row side. For each newly
created word in the matching, interchange its row with the
corresponding row with letter $b$. These row transpositions are
disjoint. Each new word returns to its original location.
A selected word in a corresponding upper row survived the move,
so its lower counterpart was already present. No other selected
word lies in a transposed row. This lifts the matching to the old
set, as illustrated in Figure~\ref{fig:swap}. A move changing
any word decreases the sum of all letters, so iteration ends at
a downward closed set.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \s/\t in {0/before,5.8/after}{
  \begin{scope}[xshift=\s cm]
    \draw (0,0) rectangle (2.4,1.4);
    \draw (0,.7)--(2.4,.7) (1.2,0)--(1.2,1.4);
    \node[left] at (0,1.05) {$r_b$};
    \node[left] at (0,.35) {$r_\ell$};
    \node[above] at (.6,1.4) {$c_1$};
    \node[above] at (1.8,1.4) {$c_2$};
    \node[below] at (1.2,-.07) {\t};
  \end{scope}
}
\draw[thick,->] (2.9,.7)--node[above]{move} (4.6,.7);
\fill[ink] (.6,1.05) circle (.10) (1.8,.35) circle (.10)
           (6.4,.35) circle (.10) (7.6,1.05) circle (.10);
\draw[thick] (1.8,1.05) circle (.10) (7.6,.35) circle (.10);
\end{tikzpicture}
\caption{One row swap in Lemma~\ref{lem:compress}. Both open and
filled circles mark present words. The filled circles show the two
matched words in these rows. The third lies outside them. Read from
right to left to lift the matching. The entry at $(r_b,c_2)$
survived because $(r_\ell,c_2)$ was present.}\label{fig:swap}
\end{figure}

Write $B(c)$ for the words differing from $c$ on at most one
axis. Thus $|B(c)|=T$.

\begin{lemma}\label{lem:low-count}
Suppose a downward closed set $H$ admits no matching of size three
on any cut. Either $H\subseteq B(0)$ or $|H|\le B_0$.
\end{lemma}
\begin{proof}
Take $x\in H$ nonzero on two distinct axes $i,j$. On any cut
separating them there cannot be both a nonzero row different from
the row of $x$ and a nonzero column different from its column.
Downward closure would put the former at the zero column and the
latter at the zero row, giving a matching with $x$.

Call an axis used if some letter on it is nonzero in $H$.
There is at most one further used axis. Indeed, put two such
axes on opposite sides of a cut separating $i,j$ and use a row
and a column supported on these axes alone. If only $i,j$ are
used, at least one admits just one nonzero letter by the same
obstruction, giving at most $2N$ words.

Suppose there is a third used axis $k$. Isolate $i$ and use a
column supported on $k$ alone. It differs from the column of
$x$ at $j$, forcing every nonzero $i$th letter to equal $x_i$.
The same holds for $j$. Thus any two axes simultaneously nonzero
in a word admit just two letters each, including zero. If all
three axes have this property there are at most eight words.
Otherwise $k$ can be nonzero only by itself. There are at most
four words with $k$th letter zero and at most $N$ others.
Now $4+N\le B_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:low}]
By Lemma~\ref{lem:leads}, $h=|E|$. Apply
Lemmas~\ref{lem:matching}--\ref{lem:low-count} to get $h\le M_0$.
All three terms occur. The coordinate space on $B(0)$ has
dimension $T$. On any cut its support is contained in the union
of one row and one column. The full coordinate blocks of sizes
$N\times2$ and $2\times2\times2$ have dimensions $2N$ and eight.
For each block choose axes of sufficient size, fix the remaining
letters at zero and extend by zero off the block. On every cut at
least one side of the block has at most two indices.
\end{proof}

For completeness, even if $d<3$ the upper bound
$h\le\max\{T,2N\}$ holds with $N=0$ for an empty axis set.
The same counting proof gives at most $T$ words in the ball
case and at most $2N$ when two axes are used together.

\subsection{Undoing the compressions}

To control $W$ itself we need the positions of the original leads.
A large set retains the ball property when we undo each move.

\begin{lemma}\label{lem:ball}
If $E$ admits no matching of size three on any cut and $|E|>B_0$,
then $E\subseteq B(c)$ for some word $c$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:low-count} the final set of
Lemma~\ref{lem:compress} lies in $B(0)$. Suppose one move on axis
$i$ takes a set $H$ into $B(c)$. Call a word in $H$ outer if it
differs from $c$ outside $i$. Such a word differs there on exactly
one axis, and the move sends its $i$th letter to $c_i$. The move
is injective on $H$, so an outer word is determined by its
projection away from $i$. If the outer words have a common
$i$th letter, replacing $c_i$ by that letter gives the required
ball. If there are none, $B(c)$ already works.

Otherwise take outer words $x,y$ with distinct $i$th letters.
Let $j,k$ be their respective axes of change outside $i$, possibly
equal. Their projections away from $i$ are distinct by injectivity.
A word agreeing with $c$ outside $i$ must use $x_i$ or $y_i$,
since a third letter would complete a matching on the cut
isolating $i$. No outer word can change an axis $r$ outside
$\{i,j,k\}$, since it would complete a matching with $x,y$ on the
cut $\{i,r\}$. Thus
\[
 |H|\le 2+(n_j-1)+(n_k-1)\le 2N,
\]
a contradiction. Reversing all moves proves the result.
\end{proof}

\subsection{Tangent spaces and the threshold}

For vectors $v_i\in V_i$ normalized by $v_i(c_i)=1$ at some word
$c$, write
\[
 \mathcal T(v)=\sum_{i\in L}
   v_1\otimes\cdots\otimes v_{i-1}\otimes V_i\otimes
   v_{i+1}\otimes\cdots\otimes v_d
\]
in the fixed order of the axes. We call this the Segre tangent
space at $\bigotimes_i v_i$. We use this linear description
throughout. For a word $x$ put $v(x)=\prod_i v_i(x_i)$.
Relative to $c$, the support of a word consists of the axes where
it differs from $c$. Write $xy$ for the word combining two
disjointly supported changes and $f_x(w)=w(x)$.

\begin{lemma}\label{lem:tangent}
The space $\mathcal T(v)$ has dimension $T$. All flattenings of its elements
have rank at most two. Restriction to $B(c)$ is an isomorphism
onto $K^{B(c)}$. For words $x,y$ supported on opposite sides of a
cut, the coordinate forms on $\mathcal T(v)$ satisfy
\begin{equation}\label{eq:tangent-rule}
 f_{xy}=v(x)f_y+v(y)f_x-v(x)v(y)f_c .
\end{equation}
\end{lemma}
\begin{proof}
On a generator varying a single factor, one side of the cut
retains all its factors. This gives \eqref{eq:tangent-rule}
by substitution. The formula expresses a flattening as the sum of
two outer products by grouping the first and last terms together.
It also determines every entry from those on $B(c)$ by splitting
a support of size at least two into two nonempty parts.
To prescribe the entries, first take the desired multiple of
$\bigotimes_i v_i$ to match the entry at $c$. Correct each
remaining entry of $B(c)$ by replacing the changed factor by
the corresponding basis vector, scaled by the required correction.
This affects no other entry of $B(c)$.
\end{proof}

\begin{proposition}\label{prop:low-examples}
Over every field the two full blocks in the proof of
Proposition~\ref{prop:low} have no center, and neither lies in
any $\mathcal T(v)$.
\end{proposition}
\begin{proof}
Choose two varying axes and separate them by a cut. The block
contains a full two-by-two submatrix. For any proposed center,
prescribe the entries of a block member there to equal those of
the center plus the identity. The difference has rank at least two.
For any normalizing word $c$, choose a word of the block differing
from $c$ on both chosen axes. Its coordinate unit tensor violates
\eqref{eq:tangent-rule}, since the left side is one and all
three entries on the right vanish.
\end{proof}

\begin{theorem}\label{thm:large-low}
Suppose $K$ is infinite, $\rho\le2$ and $h>B_0$. Then
$W\subseteq\mathcal T(v)$ for some $v$. If $h=T$ the inclusion
is an equality. In every format there is a space of dimension
$B_0$ with $\rho\le2$ that lies in no Segre tangent space.
\end{theorem}

It remains to prove the inclusion. Equality then follows from
Lemma~\ref{lem:tangent}, and the larger of the two blocks in
Proposition~\ref{prop:low-examples} has dimension $B_0$.
The next step selects coordinates on $W$ that will let us compare
matrix decompositions from different cuts.

By Lemmas~\ref{lem:leads}, \ref{lem:matching} and~\ref{lem:ball},
$E\subseteq B(c)$ for some $c$. We do not require $c\in E$.
Call a word supported on exactly one axis a \emph{single change}.
Take a minimal set $P$ of single changes such that $f_c$ and
$f_p$ for $p\in P$ separate points of $W$. This is possible
because the leads suffice. Set
\[
 \epsilon=\rk(f_c|_W),\qquad
 m=|P|,\qquad m_I=|\{p\in P:\text{the change is in }I\}|,
 \qquad m_i=m_{\{i\}} .
\]
We call $m_I$ the weight of $I$. The value $\epsilon=0$ is allowed. Call $I\mid J$ with $J=I^c$
\emph{admissible} if $m_I+\epsilon,m_J+\epsilon\ge3$, and
\emph{strong} if $m_I,m_J\ge3$. Admissible cuts suffice to
compare coefficients of single changes. On a strong cut we can
choose $w\in W\cap\ker f_c$ with two prescribed entries on one
side zero and some selected entry on the opposite side nonzero.

\begin{lemma}\label{lem:frame}
On $W\cap\ker f_c$ the entries indexed by $P$ can be prescribed
freely. Any two distinct axes can be separated by a strong cut.
Given $i$ and two axes $j,k$ different from $i$, possibly $j=k$,
some admissible cut puts $i$ opposite both.
\end{lemma}
\begin{proof}
Removing $p\in P$ leaves a nonzero vector of $W$ on which $f_c$
and all remaining selected entries vanish. Its entry at $p$ is
nonzero, so scaling and adding these vectors gives the first claim.
By separation and $m_i\le n_i-1$ we have
\[
 m+\epsilon\ge h>B_0,\qquad m\ge8,\qquad 2m_i+2\le m .
\]
A set of axes of weight less than three can be enlarged to one
side of a strong cut while keeping any one specified outside
axis outside. Indeed, even omitting that axis leaves enough
weight. Add axes until the weight first reaches three. At that
step the weight is at most $2+(m/2-1)\le m-3$.
Starting with $\{i\}$ and keeping $j$ outside gives separation.
If $m_i\ge3$ the singleton already works.

For the last claim start with $A=\{j,k\}$ and keep $i$ outside.
Enlarge as above if $m_A+\epsilon<3$. Otherwise $A$ already gives
an admissible cut, since
$m_{A^c}+\epsilon\ge h-2(N-1)\ge3$.
\end{proof}

\begin{lemma}\label{lem:pair-rule}
On every admissible cut $I\mid J$ there are functions $a_I,a_J$
on words supported in the respective sides, both equal to one at
$c$, such that on $W$
\begin{equation}\label{eq:pair-rule}
 f_{xy}=a_I(x)f_y+a_J(y)f_x-a_I(x)a_J(y)f_c
\end{equation}
whenever $x$ is supported in $I$ and $y$ in $J$.
\end{lemma}
\begin{proof}
The column of $F_I(w)$ indexed by $c|_J$ varies in dimension at
least $m_I+\epsilon$. Indeed, when $f_c=0$ we can prescribe
$m_I$ entries independently by Lemma~\ref{lem:frame}.
If $\epsilon=1$, a column with nonzero central entry supplies
one further direction. The corresponding row varies in dimension
at least $m_J+\epsilon$. Both dimensions are at least three and
one is at least four, since $m\ge8$.

The linear family $F_I(W)$ contains zero, is irreducible over the
infinite field $K$ and has pairwise differences of rank at most
two. The proof of Lemma~\ref{lem:matrix-family} uses the rank
assumption on the span only to ensure these two support bounds
and to exclude \eqref{eq:compression} at the end. Here we stop
before that exclusion. Taking zero as the translation point, we
obtain either a matrix center or containment in \eqref{eq:compression}. To exclude a center,
choose $p,q\in P$ on opposite sides. By Lemma~\ref{lem:frame}
take $w\in W$ with $f_c(w)=0$ and $f_p(w)=f_q(w)=1$.
On the two rows and columns determined by these changes,
subtracting a fixed matrix from $F_I(tw)$ gives a minor with
leading term $-t^2$. It cannot vanish for every $t\in K$.

We are left with matrices of the form $a u\ts+z b\ts$ for
fixed $a,b$. If the base entry of $a$ vanished, the base row
would lie in the line spanned by $b\ts$. The base column
similarly excludes a zero base entry of $b$. Normalize both
entries to one and call the resulting vectors $a_I,a_J$.
Substitution gives \eqref{eq:pair-rule}.
\end{proof}

\subsection{Agreement across cuts}

\begin{lemma}\label{lem:align}
There are vectors $v_i$ with $v_i(c_i)=1$ such that on every
admissible cut, for each single change $p$ on an axis $i\in I$,
we have $a_I(p)=v_i(p_i)$.
\end{lemma}
\begin{proof}
First let $p\in P$. Suppose two cuts both put some $q\in P$
opposite $p$. In \eqref{eq:pair-rule} for $pq$ take a vector with
$f_c=f_p=0$ and $f_q=1$. The value of $f_{pq}$ gives the same
coefficient of $p$ on both cuts. In general choose a selected
change opposite $p$ on each cut. There are at least two on each
opposite side. By Lemma~\ref{lem:frame} an intermediate admissible
cut puts both chosen changes opposite $p$. Compare with that cut
twice.

Now allow $p$ outside $P$. If $q\in P$ is opposite $p$ on
both cuts, take $f_c=0$ and $f_q=1$. The term involving $f_p$
in \eqref{eq:pair-rule} has the same coefficient on both cuts
by the first step applied to $q$. Subtracting gives agreement
for $p$. The same intermediate cut argument finishes the
comparison. Every axis occurs on a strong cut by
Lemma~\ref{lem:frame}, so these common values define the
remaining entries of $v_i$.
\end{proof}

\begin{lemma}\label{lem:multiplicative}
On a strong cut $I\mid J$, every word $u$ supported in $I$ satisfies
$a_I(u)=v(u)$.
\end{lemma}
\begin{proof}
Induct simultaneously for all strong cuts on the size of the
support. Normalization and Lemma~\ref{lem:align} give sizes zero
and one. Otherwise separate two changed axes by another strong
cut $B\mid C$. Write $u=xy$ for its nonempty changes on $B,C$
respectively. Both $x$ and $y$ are supported in $I$.

Since $m_J\ge3$, Lemma~\ref{lem:frame} gives $w\in W$ with
\[
 f_c(w)=f_x(w)=f_y(w)=0,\qquad f_p(w)\ne0
\]
for some $p\in P$ on $J$. Indeed, take a linear combination of
the $m_J$ vectors realizing the coordinate units on that side
with $f_c=0$. The two further linear conditions leave a nonzero
choice of coefficients. Evaluate all forms below at $w$.
The cut $B\mid C$ gives $f_u=0$. Interchanging $B,C$ if needed,
put $p$ on $C$. Applying \eqref{eq:pair-rule} on $I\mid J$,
then $B\mid C$, then $I\mid J$ again gives
\[
 a_I(u) f_p=f_{up}=a_B(x) f_{yp}=a_B(x)a_I(y) f_p .
\]
Cancel $f_p$ and apply induction to $x$ and $y$. Their supports
are disjoint, giving $v(x)v(y)=v(u)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large-low}]
For $w\in W$ take the element of $\mathcal T(v)$ matching it on
$B(c)$ by Lemma~\ref{lem:tangent}. On every strong cut the two
tensors obey the same formula \eqref{eq:tangent-rule} by
Lemmas~\ref{lem:pair-rule} and~\ref{lem:multiplicative}.
Every support of size at least two splits into two nonempty
parts on some strong cut by Lemma~\ref{lem:frame}. Induction on
support size therefore gives equality at every word.
\end{proof}

\section{Attaining the maximum}\label{sec:attain}

Let $K$ be infinite. For the affine maximum we assume $d\ge3$
and $n_i\ge2$. We exhibit irreducible families satisfying \eqref{eq:B} without a
center. To prove the lower bound it suffices to exhibit at least
as many independent directions as the corresponding term in
\eqref{eq:cap}.

\begin{lemma}\label{lem:moving-minor}
Suppose a fixed two-by-two submatrix on a fixed cut takes the
values $\left(\begin{smallmatrix}0&t\\ t&0\end{smallmatrix}\right)$
on members of $S$ for every $t\in K$. Then $S$ has no center.
\end{lemma}
\begin{proof}
After subtracting the same two-by-two matrix for every $t$, the
determinant is a polynomial in $t$ with leading term $-t^2$.
It cannot vanish on all of $K$.
\end{proof}

\begin{proposition}\label{prop:tangent}
There is an irreducible family satisfying \eqref{eq:B} without a center and with $\dim W\ge1+\sum_i(n_i-1)$.
\end{proposition}
\begin{proof}
Take all tensors supported on words which are nonzero on at most
one axis. This is a linear image of affine space, hence irreducible,
and contains zero and each of the $1+\sum_i(n_i-1)$ indicated
coordinate vectors. Across any cut every difference is supported
on the union of the all-zero row and the all-zero column, so has
rank at most two. Choose two axes on opposite sides and a nonzero
letter on each. Set the two corresponding one-axis entries equal
to $t$ and all remaining entries to zero. Together with the zero
indices this gives the submatrix in Lemma~\ref{lem:moving-minor}.
\end{proof}

\begin{proposition}\label{prop:product}
There is an irreducible family satisfying \eqref{eq:B} without a center and with $\dim W=4N$.
\end{proposition}
\begin{proof}
Choose an axis $i$ of dimension $N$ and two further axes $j,k$.
Use only two letters on each of $j,k$, including zero. Fix every
other axis outside these three at the zero letter. On this block
take all tensors with entries
\[
            u_a M_{bc}\qquad (u\in K^N,\ M\in\Mat),
\]
and extend by zero. This polynomial image is irreducible, and it
contains zero and all $4N$ coordinate vectors on the block.
Since it is supported on just these coordinates, $h=4N$.
When $j,k$ are together each tensor has rank at most one on the
cut, so a difference has rank at most two. When they are separated,
the side away from $i$ has at most two supported indices.
Taking $u$ with all entries one and varying $M$ as in
Lemma~\ref{lem:moving-minor} on the cut isolating $j$ excludes
a center. If $N\ge3$, the cut isolating $i$ detects.
In the span of the block take the sum of three coordinate units
with distinct $i$ indices and distinct pairs of $j,k$ indices.
They give a three-by-three identity submatrix.
\end{proof}

In Section~\ref{sec:four} the rank bound forced the determinant
identities on an open subset. For the final example we verify those
identities directly and use Lemma~\ref{lem:det-relation} to recover
the rank bound on both crossed cuts.

\begin{proposition}\label{prop:four}
For $d\ge4$ there is an irreducible family satisfying \eqref{eq:B} without a center and with $\dim W\ge9$.
\end{proposition}
\begin{proof}
Use two letters on each of four chosen axes, indexed by $0,1$,
and fix all other axes at the zero letter. On the block put
\[
       X(P)_{abcd}=\frac{P_{ab}P_{cd}}{\det P},
               \qquad P\in\Mat,\quad\det P\ne0,
\]
extending by zero. This is the image of the nonempty determinant
open set under a rational formula with nonvanishing denominator.
It is irreducible by Lemma~\ref{lem:irred}.

On $12\mid34$ the selected block of each point has rank at most
one. Thus a difference has rank at most two, also after extension
by zero.
On the cut $13\mid24$ its matrix on the block is $P\otimes Q$
with $Q=P/\det P$. We have $\det P\det Q=1$ and
$Q^{-1}=\adj P$. The polar form $\beta$ is unchanged under
applying the adjugate to both arguments, by its entry formula.
Thus \eqref{eq:product} and \eqref{eq:polar} hold for two such
points. Lemma~\ref{lem:det-relation} bounds the rank of the
difference by two. On $14\mid23$ replace $Q$ by $Q\ts$ and
use invariance of $\beta$ under transpose. Every remaining cut,
up to reversal and the fixed axes, has a side with at most two
supported indices. This proves \eqref{eq:B}.

To measure directions, write $p=\operatorname{vec}(P)$ in the
order $00,01,10,11$ and put $Z(P)=pp\ts/\det P$ for invertible
$P$. This is the selected four-by-four block on $12\mid34$.
The span of the differences of the $Z(P)$ contains
\[
           Y(P)=pp\ts-(\det P)Z(I_2)
\]
for every $P$, including singular matrices. Indeed this is immediate
for invertible $P$, and membership in the span is a closed condition
on the polynomial entries of $Y(P)$. Use density of the determinant
open set.

Take the four matrix units and all sums of two distinct units
except the pair $\{00,11\}$. The nine values of $Y$ are linearly
independent. For each chosen pair the corresponding off-diagonal
entry singles out its coefficient, since $Z(I_2)$ has no
off-diagonal entries except at the omitted pair and its reverse.
The four diagonal entries then recover the four remaining
coefficients. Restriction to this block is linear, proving the
lower bound.

The four matrices $Y(E_{ab})$ for $a,b\in\{0,1\}$ sum to $I_4$. Thus the matrix family $Z(P)$
has a direction of rank four and its only matrix center is zero by
Lemma~\ref{lem:matrix-unique}. Any tensor center must therefore
vanish on this block. But for $P=I_2$, fixing $c=d=0$ gives $I_2$
on the first two axes even after subtracting that center. This
contradicts rank at most one on the cut isolating the first axis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
For $\rho\le2$ apply Proposition~\ref{prop:low} to $W$ and use
$M_0\le M$ since $N\ge2$.
Otherwise choose a detecting cut. Without a matrix center,
Proposition~\ref{prop:no-cut} gives $\dim W\le9$. If $d=3$,
one side has a single active axis $i$ of support dimension three,
so $3=s_i\le n_i\le N$ and $9\le4N$.
With a matrix center, Proposition~\ref{prop:with-cut} gives
$\dim W\le4N$ unless four axes are active. In that case
Proposition~\ref{prop:nine} gives $\dim W\le9$. This establishes
the upper bound over any field. Over an infinite field, choose a
largest term of \eqref{eq:cap} and apply the corresponding one of
Propositions~\ref{prop:tangent}, \ref{prop:product} and~\ref{prop:four}.
\end{proof}

\subsection{Realizing every exceptional format}

\begin{proposition}\label{prop:product-block}
Each list of effective dimensions in Theorem~\ref{thm:centers}
occurs over every infinite field for an irreducible family
satisfying \eqref{eq:B} with $\rho\ge3$ and no center.
\end{proposition}

It remains to construct the matrix example. Starting with
alternating matrices ensures the desired rank bound on differences.
A fractional change of coordinates enlarges their affine span
while preserving that bound.

\begin{proposition}\label{prop:three-by-three}
Over any infinite field there is an irreducible family of
three-by-three matrices with full affine span, all differences
of rank at most two and no matrix center.
\end{proposition}
\begin{proof}
Use the matrices
\[
 A=\begin{pmatrix}0&-z&y\\ z&0&-x\\-y&x&0\end{pmatrix},
 \qquad C=\begin{pmatrix}0&1&0\\0&0&0\\0&0&1\end{pmatrix}.
\]
Both $I_3+AC$ and $I_3+CA$ have determinant $g=1+z-xy$.
On $g\ne0$ form the irreducible image
$X(A)=(I_3+AC)^{-1}A=A(I_3+CA)^{-1}$.

The choice of coordinates comes from the graph $w=Av$, which lies
on the quadric $v\ts w=0$ by alternation. For planes on a quadric
fourfold over $\mathbb C$, see Coskun and
Riedl~\cite[Example~3.10 and Proposition~3.11]{CR}.
The shear $u=v+Cw$ has inverse $v=u-Cw$. When $g\ne0$ it takes
$w=Av$ to $w=X(A)u$. Indeed, $w=Av$ gives $u=(I_3+CA)v$,
and conversely $w=X(A)u$ gives $(I_3+AC)w=Au$ and hence $w=Av$.

For two parameters the identity
\[
 (I_3+AC)(X(A)-X(B))(I_3+CB)=A-B
\]
follows by multiplication. The right side has zero determinant
even in characteristic two. Moreover
\[
 gX(A)=\begin{pmatrix}
 y^2&-xy-z-z^2&y+yz\\
 z-xy&x^2&-x\\
 -y&x+xz&-xy
 \end{pmatrix}.
\]
The entries span the nine monomials of degrees one and two.
Read $xy,x,y$ from the negatives of the last, middle right and
bottom left entries, then recover $z$ from the middle left and the
remaining monomials by subtraction. A linear functional vanishing
on the image gives a polynomial identity after multiplication by
$g$ and hence is zero. As $X(0)=0$, the affine span is full.

A matrix center $H$ would have rank at most one because zero
belongs to the family. Deleting row and column $i$ from $A$
gives the principal minors $x^2,y^2,z^2$ for $i=0,1,2$,
respectively. For $A\ne0$ one is nonzero. Thus $A$ has rank two in every characteristic.
For $g\ne0$ we have $\Col X(A)=\Col A$ by the invertible
right multiplier, so $X(A)$ also has rank two when $A\ne0$. Since $X(A)=H+(X(A)-H)$ is a sum of two
matrices of rank at most one, $\Col H\subseteq\Col X(A)=\Col A$
whenever $A\ne0$. The three choices
$(1,0,0),(0,1,0),(0,0,t)$ with $t\notin\{0,-1\}$ give the
three coordinate planes. Their intersection is zero. Thus $H=0$,
which fails at each of the three points.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:product-block}]
Proposition~\ref{prop:three-by-three} gives $(3,3)$ and $\rho=3$.
Use Proposition~\ref{prop:product} in format $(m,2,2)$, $m\ge3$.
Its directions fill the entire block, so all three supports are
full. The largest rank on the $m\times4$ cut is $\min(m,4)$,
attained by a rectangular matrix with an identity block of that
size. The other cuts have rank at most two. Finally use
Proposition~\ref{prop:four} on four binary axes. Its detecting
direction and the list in Theorem~\ref{thm:centers} force all
four axes to be active.
\end{proof}

\section{Rigidity in four active factors}\label{sec:rigid}

Write $\mathcal V$ for the model in Proposition~\ref{prop:four},
on the four binary axes alone. On the cut $12\mid34$ it consists
of the matrices $Z(P)=pp\ts/\det P$ with $p=\operatorname{vec}(P)$,
$\det P\ne0$. We now show that this example explains the top
two dimensions in the four-axis case.

\begin{theorem}[Four-factor rigidity]\label{thm:four-rigid}
Let $S$ be irreducible, satisfy \eqref{eq:B} and have no center.
If $e=4$, $\rho\ge3$ and $h\ge8$, then, after translation,
restriction to the active supports, a permutation of the axes and
changes of bases, $S$ is contained in $\mathcal V$.
\end{theorem}

Here restriction means removing fixed factors and reading each
two-dimensional support in a basis. We work with the original
coordinates until the choice of cut is settled. We will choose a
detecting cut with a matrix center and a full four-dimensional
support on one side. This allows the determinant relations of
Lemma~\ref{lem:reduce} to determine a single linear map between
the two sides.

\begin{lemma}\label{lem:full-side}
Under the hypotheses of Theorem~\ref{thm:four-rigid} there is a
detecting cut $A\mid B$ with a matrix center and $s_A=4$.
\end{lemma}
\begin{proof}
Take any detecting cut. By Section~\ref{sec:delete}, each side has
two active axes of support dimension two, and each side support
has dimension three or four. If either dimension is four,
Lemma~\ref{lem:matrix-family} gives the assertion after orienting
the cut. Suppose both are three.

Divide each side into two blocks as in Lemma~\ref{lem:grid}.
Project the leads of $W$ onto each block and each side. For any
set of axes $I$ the number of projected words is at most $s_I$.
Indeed, fixing the complementary letters at a lead gives a slice
in $U_I$ whose lead is the projected word, as in
Lemma~\ref{lem:side}. Thus each block uses at most two letters
(here a letter records all indices on that block). Each side
uses at most three pairs. As there are at least eight words by
Lemma~\ref{lem:leads}, both sides use exactly three pairs.
Name the letters independently so that $11$ is missing on
each side.

Crossing from $ab\mid cd$ to $ac\mid bd$ gives the nine cells
in Figure~\ref{fig:board}. At most one cell is lost, so at least
three of the four filled circles remain. They lie in distinct
rows and columns. Thus the cut detects
by Lemma~\ref{lem:matching}. Its proof uses only this cut and
allows one-dimensional factors.

One whole projection still has size four.
Before any deletion, every row meets column $00$ and every
column meets row $00$.
To lose both a row and a column by deleting one cell would require
that cell to be $(00,00)$, whose row and column have other cells.
Thus one side has support dimension at least four, hence four
by Lemma~\ref{lem:drop}. Apply Lemma~\ref{lem:matrix-family}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.67cm,y=.58cm,font=\small]
  \draw[gray] (0,0) grid[xstep=.67cm,ystep=.58cm] (4,4);
  \foreach \i/\t in {0/00,1/01,2/10,3/11}{
    \node at (\i+.5,4.48) {$\t$};
    \node at (-.62,3.5-\i) {$\t$};
  }
  \node at (2,5.2) {$bd$};
  \node at (-1.7,2) {$ac$};
  \foreach \i/\j in {0/0,0/1,0/2,1/0,2/0}
    \draw[thick] (\i+.5,3.5-\j) circle (2.1pt);
  \foreach \i in {0,...,3}
    \fill[ink] (\i+.5,\i+.5) circle (2.4pt);
  \node[anchor=west,align=left] at (5.2,3.1)
    {$ab,cd\in\{00,01,10\}$};
  \fill[ink] (5.5,2) circle (2.4pt);
  \node[anchor=west] at (5.9,2) {complementary pairs};
  \draw[thick] (5.5,.95) circle (2.1pt);
  \node[anchor=west] at (5.9,.95) {other allowed pairs};
\end{tikzpicture}
\caption{Changing the cut when both supports have dimension three.
At least eight of the nine circles represent leads. Removing any
one circle leaves a matching of size at least three and all four
labels on at least one side.}\label{fig:board}
\end{figure}

\begin{lemma}\label{lem:graph}
For the cut in Lemma~\ref{lem:full-side} and the open set of
Lemma~\ref{lem:patch}, there is a linear isomorphism
$\Phi:\Mat\to\Mat$ with
\[
     \Phi(P_x)=(\det P_x)Q_x,\qquad
     \det\Phi(P)=c\det P\quad(P\in\Mat),
\]
where $c$ is the constant of Lemma~\ref{lem:reduce}.
\end{lemma}
\begin{proof}
The $P_x$ span $\Mat$. Each is the nonzero reading of a column
generating the residual column line. These lines together span
at least the column support of the differences on $S^\circ$,
which has dimension four by Lemma~\ref{lem:closure}.
Put $R_x=(\det P_x)Q_x=c\adj(Q_x^{-1})$. By
Lemma~\ref{lem:reduce} and invariance of $\beta$ under adjugation,
\[
 \det R_x=c\det P_x,\qquad
 \beta(R_x,R_y)=c\,\beta(P_x,P_y).
\]
On the span of the pairs $(P_x,R_x)$ the second equality holds
by bilinearity. An element $(P,0)$ of this span therefore has
$\beta(P,P_x)=0$ for every $x$, so $P=0$ by nondegeneracy.
The second projection is injective and the first is surjective.
Consequently both are isomorphisms. The span is the graph of a
linear map $\Phi$ as claimed. The determinant identity extends
from generators to scalar multiples by homogeneity and to sums
by the polar identity. In characteristic two the polar identity
alone would leave the values on generators undetermined. Indeed,
adding $P_{11}$ to $P_{00}$ changes the determinant by $P_{11}^2$,
whose polar form vanishes in characteristic two.
\end{proof}

\begin{lemma}\label{lem:similarity}
Every linear isomorphism $\Phi$ of $\Mat$ with
$\det\Phi(P)=c\det P$ for a fixed $c\ne0$ has the form
$P\mapsto LPR$ or $P\mapsto LP\ts R$ for invertible $L,R$.
\end{lemma}
\begin{proof}
Factor the two rank-one images of $E_{00},E_{11}$ as $uv\ts,wt\ts$.
Take $L=[\,u\ \ w\,]$ and let $R$ have rows $v\ts,t\ts$.
As $LR=\Phi(I_2)$ has determinant $c$, the map
$P\mapsto L^{-1}\Phi(P)R^{-1}$ preserves determinant and fixes
both diagonal units. Comparing determinants before and after adding
each such unit shows that both diagonal entries are unchanged.
The product of the off-diagonal entries is therefore unchanged too.
The two off-diagonal units must map to multiples of different
off-diagonal units. Their sum shows that the multipliers are
reciprocals. Conjugation by a diagonal matrix and, if needed,
transposition realize precisely these actions.
\end{proof}

\begin{lemma}\label{lem:model}
In the $12\mid34$ coordinates the model $\mathcal V$ is the
solution set of
\[
     Y=Y\ts,\qquad \rk Y\le1,\qquad Y_{00,11}-Y_{01,10}=1.
\]
Over an infinite field its direction space on the crossed cut
$13\mid24$ is the tensor product of two spaces of symmetric
two-by-two matrices.
\end{lemma}
\begin{proof}
The equations hold on $Z(P)$. Conversely, a solution has a
nonzero diagonal entry $Y_{ii}$, since otherwise the principal
two-by-two minors give $Y_{ij}^2=0$ for all $i,j$. With $p$ the
$i$th column, one has $Y=pp\ts/Y_{ii}$. The last equation gives
$\det P=Y_{ii}$, where $\operatorname{vec}(P)=p$.
This reconstruction uses no square root.

Subtract the fixed array with ones at $(00,11)$ and $(11,00)$
and zeros elsewhere. The resulting entry at $(ab,cd)$ depends
only on the integer sums $a+c$ and $b+d$. The only ambiguous
products in $P_{ab}P_{cd}$ are $P_{00}P_{11}$ and $P_{01}P_{10}$,
and division by $\det P$ makes their difference one.
Each symmetric two-by-two matrix is a function of the sum of
its indices. Conversely, the indicators of the three sums
$0,1,2$ are symmetric matrices. Their products expand any
function of the two sums, so these arrays form precisely the
stated tensor product. All nine pairs of sums occur. Thus the
space has dimension nine, and Proposition~\ref{prop:four}
supplies nine independent directions when $K$ is infinite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four-rigid}]
Take the matrix center $D$ supplied by Lemma~\ref{lem:full-side},
viewed as a tensor. By Lemma~\ref{lem:split-support}, the residuals
lie in the product of the supports on the two sides. To see how
to recover them, take a direction nonzero at a word $b$. On each
inactive axis normalize the fixed vector to have value one at
its letter in $b$. On either side of the cut the two readings
on each binary support give an isomorphism to $K^2$. The inverse
images of the two coordinate vectors give independent columns.
For a support that includes fixed axes, evaluating those columns
at the fixed letters in $b$ removes the fixed vectors. Multiplying
back by their entries recovers the original columns.

On $S^\circ$, Lemmas~\ref{lem:cross} and~\ref{lem:graph}
give the selected entries of $x-D$ as
\[
                (P_x)_{ab}\,\Phi(P_x)_{cd}/\det P_x .
\]
By Lemma~\ref{lem:similarity}, applying $\Phi^{-1}$ to the second
pair amounts to basis changes and possibly exchanging the last two
axes. The resulting array belongs to $\mathcal V$. By
Lemma~\ref{lem:model} membership is closed, so the same translation
and transformations work on all of $S$. In the reverse direction,
write $J_1,\dots,J_4$ for the four column pairs just constructed.
If $\Phi(P)=LPR$, one reconstructs each residual from $Z(P)$
by applying $J_1,J_2,J_3L,J_4R\ts$ on its four axes and inserting the
fixed vectors. For $\Phi(P)=LP\ts R$ first interchange the last
two axes. In either case the same embeddings work for every point.
\end{proof}

\begin{proposition}\label{prop:four-converse}
Let $S$ be any subfamily of $\mathcal V$, allowing linear
embeddings of the four factors, insertion of fixed nonzero
factors, permutation of axes and translation. Then $S$ satisfies
\eqref{eq:B}. Over an infinite field, if $h=9$, then $S$ has
no center and its direction space in model coordinates is the
one in Lemma~\ref{lem:model}. Neither assertion requires
irreducibility.
\end{proposition}
\begin{proof}
The rank calculation in the proof of Proposition~\ref{prop:four}
works over any field. It gives \eqref{eq:B} on the whole model
and hence on every subfamily. The operations preserve the rank bound
on corresponding cuts. A center in the ambient space would give one
in model coordinates by undoing the translation and permutation,
applying left inverses on the four factors and contracting each
fixed factor with a functional taking value one on it.

This retraction shows that the embedding is injective on
directions. Thus for $h=9$ the direction space in model coordinates
has dimension nine. It lies in that of $\mathcal V$ and hence
equals it. In particular $I_4$
is a direction on $12\mid34$. By Lemma~\ref{lem:matrix-unique}
zero is the unique matrix center on that cut. Yet every model point
has a slice proportional by a nonzero scalar to the invertible $P$,
obtained by fixing the second pair at a nonzero entry of $P$.
Thus zero cannot be a tensor center.
\end{proof}

\subsection{Both sides of the threshold}

We give examples over any infinite field. We will compute their
spans by keeping track of the coefficients after clearing one
denominator.

\begin{lemma}\label{lem:chart}
Let $m_i$ be distinct monomials in finitely many variables,
$f=\sum_i d_i m_i\ne0$, and on $f\ne0$ let
\[
              f(t)(Y(t)-Z)=\sum_i m_i(t)C_i
\]
for a fixed $Z$ and fixed arrays $C_i$. If $C_j=0$ for some
$j$ with $d_j\ne0$, the directions of this image span exactly
$\Span\{C_i\}$.
\end{lemma}
\begin{proof}
Every difference belongs to that span. A linear functional $\ell$
annihilating all differences has constant value $b$ on the image.
Clearing the denominator and comparing coefficients gives
$\ell(C_i)=d_i(b-\ell(Z))$, since the domain is dense in affine
space over the infinite field. The $j$th equation forces
$b=\ell(Z)$, giving the reverse inclusion by duality.
\end{proof}

\begin{proposition}\label{prop:eight}
There is an irreducible subfamily of $\mathcal V$ with $h=8$,
$\rho\ge3$, four active axes and no center.
\end{proposition}
\begin{proof}
Take $P=\left(\begin{smallmatrix}1&t\\u&t^2\end{smallmatrix}\right)$
with $f=t^2-tu\ne0$. Since $\det P=f$, pairing $P$ with
$f^{-1}P$ gives exactly $Y=Z(P)\in\mathcal V$. The image is
irreducible by Lemma~\ref{lem:irred}. Take $Z$ in
Lemma~\ref{lem:chart} to have ones at $(00,11),(11,00),(01,01)$
and zeros elsewhere. Then $f(Y-Z)$ has zero coefficient of $t^2$.
Its other monomials are
\[
        1,\quad t,\quad u,\quad tu,\quad t^3,\quad u^2,\quad
        t^2u,\quad t^4 .
\]
The entries at $0000,0001,0010,0110,0111,1010,1011,1111$
respectively read off these monomials. Their coefficient arrays
are independent, so $h=8$. The sum of the coefficients of
$1,u^2,t^4$ is $\operatorname{diag}(1,0,1,1)$, which detects.
The matrix center is uniquely zero on this cut, and no point
is simple. Theorem~\ref{thm:centers} leaves only the four-axis
format in these ambient dimensions.
\end{proof}

\begin{proposition}\label{prop:seven}
There is an irreducible family satisfying \eqref{eq:B}, with
$h=7$, $\rho\ge3$, four active axes and no center, for which no
combination of translations, basis changes and axis permutations
gives a subfamily of $\mathcal V$.
\end{proposition}
\begin{proof}
For $a,c\in K$ and $b\in K^\times$ put
\[
   P=\begin{pmatrix}a&1\\b&0\end{pmatrix},\quad
   Q=\begin{pmatrix}c&1\\ b^{-1}&0\end{pmatrix},\qquad
   X_{ijkl}=P_{ij}Q_{kl}.
\]
The image is irreducible. On $12\mid34$ the outer products have
rank one since $X_{0101}=1$. Thus differences have rank at most
two. The block on rows and columns $00,01,10$ is
\[
          \begin{pmatrix} ac&a&a/b\\ c&1&1/b\\bc&b&1\end{pmatrix},
\]
with all other entries zero. Clear the denominator $b$ after
subtracting the two constant entries. The seven remaining
monomials are distinct and none equals $b$. Lemma~\ref{lem:chart}
gives precisely the seven corresponding matrix units as a basis
of the direction space. Their span contains the permutation
matrix on this block interchanging the last two indices. Thus
the cut detects and its only matrix center is zero. Every point
has an invertible slice $P$, so there is no tensor center.

For the crossed cuts, $\det P\det Q=1$ and
\[
        R=(\det P)Q=\begin{pmatrix}-bc&-b\\-1&0\end{pmatrix}.
\]
For two parameter values the entry formula gives
$\beta(R,R')=-(b+b')=\beta(P,P')$. Since $R=\adj(Q^{-1})$,
Lemma~\ref{lem:det-relation} gives the rank bound on $13\mid24$.
Transposing the $Q$ factors gives it on $14\mid23$ as well.
The other cuts have a side of dimension at most two. Again
Theorem~\ref{thm:centers} implies that all four axes are active.

Finally the directions include the unit at the all-zero word
and the four units indexed by a single $1$. Fix any permutation
of the axes. After the permutation, take the units indexed by
$0000$ and $0010$. They have the same left factor on $12\mid34$.
After any changes of bases their
images $Z,H$ still have a common left factor and are independent.
Translation has no effect on directions. Thus
$Z_{ab}H_{cd}=Z_{cb}H_{ad}$ for all indices. In a subfamily
of $\mathcal V$ both matrices would be symmetric. Applying this
identity again after transposing gives $Z_{ab}H=H_{ab}Z$.
An entry with $Z_{ab}\ne0$ yields a contradiction.
\end{proof}

\section{Equality for the affine span}\label{sec:equality}

Throughout this section $K$ is infinite, $d\ge3$ and $n_i\ge2$.
We describe the entire affine hull and the restrictions on a family
inside that hull. In particular, spanning a model affinely does
not require Zariski density in it.

\begin{theorem}\label{thm:equality}
Let $S$ be irreducible. Then $S$ satisfies \eqref{eq:B}, has no
center and has $h=M$ if and only if at least one of the following
descriptions holds up to translation, changes of basis in each
factor and permutation of the axes. In cases 2 and 3, each unused
axis carries a fixed nonzero vector.
\begin{enumerate}
\item \emph{Tangent space.} $M=T$ and $S$ spans a Segre tangent
space $\mathcal T(v)$ affinely.
\item \emph{Three factors.} $M=4N$ with $N\ge3$. The family spans
the full $N\times2\times2$ block affinely, lies in
\[
    \{u\otimes P\mid u\in K^N,\ P\in\Mat\},
\]
and contains such a tensor with $u\ne0$ and $\det P\ne0$.
\item \emph{Four factors.} $M=9$, so $N=2$ and $4\le d\le8$.
The family lies in $\mathcal V$ and spans its nine-dimensional
affine hull. In the crossed ordering its direction space is the
tensor product of two spaces of symmetric $2\times2$ matrices.
\item \emph{The full binary three-factor space.} $M=8$, so
$d=3$ and all $n_i=2$. The family spans the ambient space affinely
and lies in no translate of the cone of simple tensors.
\end{enumerate}
\end{theorem}

\begin{proof}
The formula for $M$ gives $M\ge8$. Equality requires $N=2$ and
$d=3$, and these suffice. In that format each cut has a side
of dimension at most two, so \eqref{eq:B} holds for the entire
space. This proves the last case. Full affine span alone would
not suffice. The whole space has no center because it contains a
translate by any proposed center of a nonsimple tensor. The cone
of simple tensors also spans the space, since it contains zero
and all the coordinate tensors, but has center zero. Both families
are irreducible, the latter by the product parametrization.
All three axes are active for a spanning family, so
Theorem~\ref{thm:recover} tests the last requirement.

Suppose now $M>8$. Then $M>B_0$, since $M\ge4N$.
If $h=M$ and $\rho\le2$, Theorem~\ref{thm:large-low} places $W$
in one tangent space. Its dimension is $T\le M$, so $M=T$ and
$W$ equals that space. Conversely $M=T$ implies $M>8$, since
$T=4$ in the binary three-factor format. A family with this
direction space satisfies \eqref{eq:B} by Lemma~\ref{lem:tangent}.
A center would contradict Corollary~\ref{cor:centered-low}.

For the remaining necessity suppose $\rho\ge3$, $S$ satisfies
\eqref{eq:B}, $S$ has no center and $h=M$. Apply
Theorem~\ref{thm:centers}. The format $(3,3)$ would give
$h\le9<4N$. Consider $(2,2,m)$, $m\ge3$. The support bound
\[
                     M=h\le4m\le4N\le M
\]
forces $m=N$ and $W$ equals the whole support block. Indeed, in
bases adapted to the singleton supports, any direction vanishes
outside the product of the supported coordinates. This product
has exactly $4N$ coordinates.

After removing inactive axes, a detecting cut must separate the
$N$-dimensional factor from the two binary factors. The support
dimensions on its two sides are $N$ and $4$ because the block is
full. Proposition~\ref{prop:no-cut} therefore forces a matrix
center on that cut. Subtract it. The residuals are supported in
the block by Lemma~\ref{lem:split-support}, applied on both sides,
and have the form $u\otimes P$. In the original small factors
this means that the slice at letter $a$ of the large factor is
$u_a A P B\ts$ with $A,B$ the two embeddings, apart from the
fixed vectors. If $u\ne0$, choose $a$ with $u_a\ne0$. This slice has
the same rank as $P$, even when $P=0$. All other slices are multiples
of it, so the rank across the first small factor is $\rk P$.
If every such $P$ were singular, all residuals would be simple.

Conversely, for the three-factor description the difference of
two points has rank at most two across the large factor. The
other nontrivial cuts isolate binary factors after dropping fixed
axes, giving \eqref{eq:B}. Since the family spans the block
affinely, its directions fill the $N\times4$ matrix space.
Indeed, the block consists of arbitrary slices $A P_a B\ts$
with the fixed factors reinserted. The two column maps are
injective, so the $N$ slices give $4N$ independent coordinates.
A three-by-three identity block now gives a direction of rank
three. The translated family has zero as a matrix center on this
cut, and this center is unique by
Lemma~\ref{lem:matrix-unique}. The stipulated point with
$u\ne0$ and $\det P\ne0$ prevents zero from being a tensor center.

Finally the format $(2,2,2,2)$ forces $d\ge4$ and $M=h\le9$,
hence $M=9$. The formula for $M$ gives $N=2$ and then $T=d+1\le9$.
Theorem~\ref{thm:four-rigid} gives the required containment and
Proposition~\ref{prop:four-converse} gives the converse and
the direction space. On corresponding cuts the allowed operations
preserve the ranks of differences and of residuals measured from
the transformed center. Indeed, the factor maps act by left and
right multiplication, and their left inverses give the reverse
inequality. Contract fixed factors as in Lemma~\ref{lem:fixed}.
These same inverses pull back even a center outside the embedded
space.
\end{proof}

\begin{corollary}\label{cor:ties}
If $T=4N=M$ or $T=9=M$ with $d\ge4$, there are extremal
families both with $\rho\le2$ and with $\rho\ge3$.
These two families are inequivalent under translation, permutations
of axes and changes of bases. For binary factors the only case of a tie between the tangent
and four-factor descriptions is $d=8$.
\end{corollary}
\begin{proof}
In both ties the tangent space itself gives $\rho\le2$.
For $T=4N=M$ we have $N\ge3$, and the product family has a
direction of rank at least three on the $N\times4$ cut.
For $T=9=M$ with $d\ge4$, the quadratic model $\mathcal V$
has a direction of rank four on $12\mid34$.
Translations preserve the direction space.
After the permutation, the basis changes and their inverses
act by left and right multiplication on corresponding cuts,
so the two rank conditions remain distinct. For binary factors the
formula reduces to $M=8$ at $d=3$ and $M=\max\{d+1,9\}$
thereafter. Thus the four-factor case alone occurs at $4\le d\le7$,
both cases at $d=8$, and the tangent case alone at $d\ge9$.
\end{proof}

\section{Dimension of the closure}\label{sec:dimension}

We now count independent parameters. Throughout this section
$K$ is infinite, $d\ge3$ and $n_i\ge2$.
For a nonempty subset $X$ of a finite-dimensional coordinate space
write $K[X]$ for the ring of polynomial functions on $X$, so
$\delta(X)=\dim_{\mathrm{Krull}}K[X]$. All closures remain in
the space of $K$-points.

\begin{lemma}\label{lem:dimension}
Dimension is monotone under inclusion and unchanged by closure.
In an irreducible set $X$ every nonempty open subset has dimension
$\delta(X)$, and every subset of that dimension is dense.
For any nonempty $X$, an image under rational formulas with
nonvanishing denominators has dimension at most $\delta(X)$. An affine map
injective on the affine hull of $X$ preserves dimension.
In particular $\delta(S)\le h$, with equality precisely when
$\overline S$ is the affine hull of $S$.
\end{lemma}
\begin{proof}
Inclusions give quotient maps on coordinate rings, and closure
does not change the vanishing ideal. On an irreducible set $X$,
a product vanishing identically has a factor vanishing identically,
so $K[X]$ is a domain. Every nonempty open subset is dense.
For a nondense subset, the quotient map has nonzero kernel.
A chain of primes of the quotient pulls back to a chain to which
the zero ideal can be prepended, giving strict dimension drop.

Recall why the dimension here is finite and equals the
transcendence degree of the fraction field for irreducible $X$.
By Noether normalization the finitely generated domain $K[X]$
is integral over a polynomial subring. Incomparability preserves
the lengths of prime chains under contraction. Lying over and
going up lift chains in the other direction. The polynomial ring
has dimension its number of variables, and the extension of
fraction fields is algebraic.

For irreducible $X$, substitution embeds the image's coordinate ring
in the fraction field of $K[X]$. Indeed, after clearing denominators,
vanishing on the image means precisely that the numerator is zero
as a function on $X$. Comparing transcendence degrees proves the
bound. For general $X$ decompose it into
finitely many irreducible pieces by Noetherianity. The dimension
of a union of two sets is the larger of their dimensions. Indeed,
the vanishing ideal of the union is the intersection of their
ideals, so the first prime in any chain over it contains at least
one of them. This proves the bound for the whole image.
In the affine case an inverse on the image of the affine hull
extends to an affine map of the ambient spaces. Thus both
inequalities hold. An affine space of linear dimension $h$ has
coordinate ring a polynomial ring in $h$ variables, since $K$ is
infinite. The last assertion follows by applying the density
criterion inside the affine hull.
\end{proof}

\begin{lemma}\label{lem:cone}
The cone $\Sigma$ of simple tensors is closed and irreducible.
It has dimension $T$ and spans $V$.
\end{lemma}
\begin{proof}
Closedness follows from Lemmas~\ref{lem:rank} and~\ref{lem:simple}.
The cone is a polynomial image of the space of factors and scalars.
It contains zero and every coordinate unit tensor.
On the open set where the entry $s$ at a fixed word is nonzero,
normalize each factor to have value one at the chosen letter.
This gives $s$ and $\sum_i(n_i-1)$ free parameters.
Conversely these normalized entries are read from the entries
at words differing in one letter by dividing by $s$.
Apply Lemma~\ref{lem:dimension} to both maps.
\end{proof}

\begin{lemma}\label{lem:rank-cone}
The cone of $m$-by-$p$ matrices of rank at most $k$ is closed and
irreducible. For $m,p\ge1$ and $k=1$ it has dimension $m+p-1$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:rank} for closedness. Factoring through a
basis of the column space and padding by zeros exhibits the cone
as the image of matrix multiplication with inner dimension $k$.
For rank one, a nonzero pivot together with the other entries in
its row and column gives $m+p-1$ freely chosen coordinates with
only the pivot required to be nonzero. Vanishing of the two-by-two
minors recovers the remaining entries by division by that pivot.
Apply Lemma~\ref{lem:dimension}.
\end{proof}

\begin{lemma}\label{lem:singular}
The set $X$ of singular three-by-three matrices is irreducible
of dimension eight. A nonempty subset of $X$ whose pairwise
differences are singular has dimension at most seven.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:rank-cone} and observe that the determinant
cuts out a proper closed subset in dimension nine. Projecting
away the bottom right entry covers the open set where the top
left two-by-two minor is nonzero, since there the determinant
equation solves for the missing entry. Thus the dimension is
eight. If the subset were dense, the determinant of the difference
would vanish on every pair of singular matrices by extending in
each variable separately. But the difference of
$\operatorname{diag}(1,1,0)$ and $\operatorname{diag}(0,0,1)$
is invertible. The strict drop in Lemma~\ref{lem:dimension}
gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
A family with center $D$ lies in $D+\Sigma$, so its dimension
is at most $T$. Lemmas~\ref{lem:dimension} and~\ref{lem:cone}
give exactly the stated equality criterion in this case.

Suppose now that $S$ has no center. We first show that a detecting
cut forces $\delta(S)<B_0$. On such a cut $A\mid B$, choose
$s_A$ rows and $s_B$ columns separating the two supports.
This reading is injective on $W$ by the argument of
Lemma~\ref{lem:drop}, hence injective on each translate of $W$.
By Lemma~\ref{lem:dimension} it preserves the dimension of the
family after any fixed translation.

If the cut has no matrix center, both supports have dimension
three by Lemma~\ref{lem:matrix-family}. Subtract one member of
$S$. By \eqref{eq:B} the resulting three-by-three matrices and
all their differences are singular. Lemma~\ref{lem:singular}
gives $\delta(S)\le7$. If there is a matrix center, subtract it
instead. The readings then have rank at most one, yielding
$\delta(S)\le s_A+s_B-1$ by Lemma~\ref{lem:rank-cone}.
By Proposition~\ref{prop:with-cut} this is at most $7$ in the
four-axis case, and at most $m+3$ in the three-axis case.
For $3\le m\le N$ we have $m+3<\max\{2N,8\}$. This proves the
strict inequality in both cases.

With no detecting cut, the bound on linear spaces in
Section~\ref{sec:low} gives $\delta(S)\le h\le M_0$.
For equality both inequalities must be equalities, and the
closure is the whole affine hull by Lemma~\ref{lem:dimension}.
Conversely these conditions give $\delta(S)=M_0$.
To attain $M_0$ without a center take a largest of the coordinate
tangent space in Proposition~\ref{prop:tangent} and the two full
blocks in Proposition~\ref{prop:low-examples}. Each is an
irreducible linear space over $K$. If $T=M_0$ the cone $\Sigma$
also attains $M_0$, with center zero.
\end{proof}

Table~\ref{tab:model-dim} shows why a sharp affine bound alone
can give little information on the parameter count. In particular,
for four binary factors the binary three-axis block has dimension
eight, whereas $\mathcal V$ spans nine dimensions using just three
parameters.

\begin{table}[H]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Full family & $\delta(S)$ & $h$\\
\midrule
Segre tangent space & $T$ & $T$\\
Full $N\times2$ block & $2N$ & $2N$\\
Full $2\times2\times2$ block & $8$ & $8$\\
Product family of Proposition~\ref{prop:product} & $N+3$ & $4N$\\
Four-axis model $\mathcal V$ & $3$ & $9$\\
Matrix family of Proposition~\ref{prop:three-by-three} & $3$ & $9$\\
\bottomrule
\end{tabular}
\caption{Dimension of the closure and dimension of the affine hull
for the indicated models over an infinite field. Unused factors
are fixed and nonzero.}\label{tab:model-dim}
\end{table}

The first three rows are linear spaces, and the product family
is a copy of the rank-at-most-one cone of size $N\times4$.
The two dimensions are unchanged by inserting fixed nonzero
factors, since contraction gives a linear left inverse.
Here $N$ and $T$ refer to the original format before any
additional fixed factors are inserted.
For $\mathcal V$, on $Y_{00,00}\ne0$ normalize $P_{00}=1$.
The other three entries of $P$ vary subject to $\det P\ne0$,
and $Y_{00,ab}/Y_{00,00}$ recovers each $P_{ab}$.

\Needspace{7\baselineskip}
For the last row, with indices starting at zero, write
$D'=1-X_{10}=1/g$ in Proposition~\ref{prop:three-by-three}.
Then
\[
     x=-X_{12}/D',\qquad y=-X_{20}/D',\qquad
     z=(X_{10}-X_{22})/D'.
\]
Thus both three-parameter counts are exact by
Lemma~\ref{lem:dimension}.

\Needspace{17\baselineskip}
\section{Formalization}\label{sec:lean}

The accompanying Lean project uses Lean~4.35.0 and fixes mathlib
in its Lake manifest. Import \code{IrreducibleTensorCenters} and
open the namespace of the same name. The coordinates have type
\code{Arr n K}, functions on the product of the finite index sets.
For a cut, \code{flat} indexes both rows and columns by full words,
reading only the letters on the appropriate side. Repeating rows
or columns preserves rank, and retaining one copy of each recovers
the ordinary flattening when the index sets are nonempty. A
proposed matrix center can likewise be restricted to the retained
rows and columns. The rank and support comparisons are
\code{rank\_compact} and \code{dim\_compact}. The hypothesis
\code{Irred id S} uses the principal open intersection criterion of
Lemma~\ref{lem:irred}. The predicate \code{HighRank S} quantifies
over a cut and an element of \code{diffSpan K S}.

The predicate \code{IsFour} uses the coordinate readings in
Lemma~\ref{lem:grid} and a determinant similitude on the second
pair. The theorem \code{four\_reconstruct} gives the actual
inclusion in a translate of the image of the model under
\code{FourChart.insertAxes}. Its four active matrices have
independent columns and its remaining vectors are nonzero.
The definition \code{familyDim} uses the Krull dimension of the
coordinate ring of polynomial functions on the given points.
The predicate \code{PlacedDimensions} records both entries of a
row of the dimension table for one and the same family after
embedding the factors, inserting fixed vectors and translating.
The following declarations are entry points for the main results.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Proposition~\ref{prop:unique} & \code{center\_unique}\\
Theorem~\ref{thm:centers} & \code{exceptional}, \code{common\_center}\\
Theorem~\ref{thm:detect} & \code{center\_iff\_three\_point}, \code{triple\_recover}\\
Theorem~\ref{thm:recover} & \code{center\_linear\_test}, \code{recover\_single\_cut}\\
Proposition~\ref{prop:nine} & \code{four\_side\_bound}\\
Proposition~\ref{prop:low} & \code{lowRank\_maximum}\\
Theorem~\ref{thm:large-low} & \code{large\_lowRank\_tangent}, \code{lowRank\_boundary}\\
Theorem~\ref{thm:affine} & \code{affine\_maximum}\\
Theorem~\ref{thm:four-rigid} & \code{four\_rigid}, \code{four\_reconstruct}\\
Proposition~\ref{prop:four-converse} & \code{FourChart.transformed\_converse}, \code{IsFour.no\_center}\\
Proposition~\ref{prop:eight} & \code{FourChart.Eight.eight\_model}\\
Proposition~\ref{prop:seven} & \code{FourChart.Seven.seven\_obstruction}\\
Theorem~\ref{thm:equality} & \code{extremal\_coordinate\_types}\\
Theorem~\ref{thm:dimension} & \code{dimension\_maxima}, \code{dim\_noncentered\_eq}, \code{dim\_centered\_eq}\\
\bottomrule
\end{tabular}
\end{center}

\noindent Project reference\quad
\url{https://github.com/ixixi/irreducible-tensor-centers}

\paragraph{Acknowledgments and use of AI.}
The proofs use the Lean theorem prover and the mathlib library.
OpenAI Codex contributed to proof development, Lean formalization,
literature checks, manuscript drafting, review and typesetting
checks. An external review generated by a language model proposed
extensions and proof strategies that informed this revision.

\Needspace{15\baselineskip}

\end{document}